\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Finite-Menu Aliases and Open-Band Identification of Curved-Space TE Admittance under a Passive Oscillator Cap}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{26 December 2026 (Revision 4)}
\hypersetup{pdftitle={Finite-Menu Aliases and Open-Band Identification of Curved-Space TE Admittance under a Passive Oscillator Cap},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
Finite optical records need not distinguish geometric propagation from stationary dispersive material. For a fixed spherical transverse-electric (TE) port in a normalized Schwarzschild annulus, we establish resource bounds against flat, radially stratified, impedance-matched positive Stieltjes media with a local oscillator-strength cap and no instantaneous nonvacuum term. Independent spatial calibration at one frequency forces a sharp positive quadratic mismatch at a second frequency. Without it, every fixed finite menu admits exact material aliases at sufficiently weak curvature, yet no allowed material matches an open band at fixed positive curvature. The passive-port Herglotz property yields an explicit real-band gap and a sufficient deterministic menu of $O(\lambda^{-1}\log(1/\lambda))$ tags. On an interior sub-band, the actual confluent TE sensitivity gives placement-uniform aliases, including deterministic adaptive stopping. A private continuous uniform tag separates almost surely with exact reports and with uniform high confidence at positive certified precision; a physical repeated-jet alias obstructs precision. We remove the continuous-randomization idealization by an explicit finite rational midpoint menu and exactly one physical measurement. A quantitative inverse estimate for the normalized confluent Gram matrix, bounded below by $\exp[-C m^2\log(m+1)]$, extends the nonlinear legal alias construction to growing counts. At fixed confidence and the certified positive precision, necessary support grows at least as $\sqrt{\log(1/\lambda)/\log\log(1/\lambda)}$, while support $O(\lambda^{-1}\log(1/\lambda))$ suffices. The corresponding necessary and sufficient worst-case fair-bit bounds are logarithmic in the logarithm and logarithmic in $1/\lambda$, respectively. These nonmatching certificates are not sharp minimax laws or laboratory feasibility claims.
\end{abstract}

\section{Question and fixed apparatus}
The electromagnetic metric representation of a static geometry is classical \cite{plebanski}; passivity and oscillator-strength constraints restrict the transparent dispersion that actual effective media can realize \cite{shim,welters}. Neither fact alone decides what a \emph{single scalar boundary port} can distinguish. Our question is whether removing a spatial calibration changes the answer even if many exact frequency samples remain available, and whether complete open-band data restore identification. We work with one specified geometry, polarization, and material class; no universal inverse-Maxwell theorem is claimed.

Use radius \(s=r/L\in[1,2]\), fixed \(L>0\), \(0<\lambda\le 1/20\). In isotropic coordinates normalize the Schwarzschild lapse and spatial conformal factor to one at the outer sphere:
\[
 a(s)=\frac{(1-\lambda/(2s))/(1+\lambda/(2s))}
 {(1-\lambda/4)/(1+\lambda/4)},\qquad
 b(s)=\frac{(1+\lambda/(2s))^2}{(1+\lambda/4)^2}.
\]
Vacuum Maxwell in this static reference has isotropic constitutive representation
\[
 n_G(s)=\frac{b(s)}{a(s)}
 =\frac{(1+\lambda/(2s))^3}{1-\lambda/(2s)}
   \frac{1-\lambda/4}{(1+\lambda/4)^3}.
\]
Let \(h=n_G-1\), \(f=2/s-1\). Then \(h>0\) in the open shell,
\(h(2)=0\), \(1\le n_G<1.051\), and \(h=\lambda f+O(\lambda^2)\)
uniformly. The bound follows by differentiating the positive factors or by maximizing at \(s=1,\lambda=1/20\).

Choose \(k=\omega L/c\), \(k_0=1/8\), \(H=5/32\), and the operating interval \(I_k=[3/32,H]\). The flat comparator is stationary, spatially local, reciprocal, radial and impedance matched, with
\begin{equation}\label{eq:stieltjes}
 \varepsilon_r=\mu_r=n_F(s,k)=1+\int_{(H,\infty)}
  \frac{d\mu_s(\rho)}{\rho^2-k^2},\qquad
  \mu_s\ge0,\quad \mu_s((H,\infty))\le B=\frac1{64}.
\end{equation}
The measures are measurable kernels, finite susceptibility at the band edge is required, and \(1\le n_F\le2\) throughout the real operating band. The outer face and exterior are vacuum. In physical frequency units the per-channel local strength cap is \(S=\omega_0^2\), where \(\omega_0 L/c=k_0\); the combined electric and magnetic cap is \(2S\). There is no uniform upper resonance cutoff, nor any instantaneous susceptibility other than vacuum. The cap is a premise, not a universal magnetic sum rule.

Take one real toroidal electric harmonic of degree \(\ell=1\), write \(u(r)=r e(r)\) for its radial electric coefficient, and impose outer coefficient \(E_0\ne0\) with zero tangential electric field at the inner sphere. In the \(e^{-i\omega t}\) convention, Maxwell gives
\[
 (n^{-1}u_r)'_r+
  [(\omega/c)^2n-2/(r^2n)]u=0.
\]
Set \(v(s)=u(Ls)/(2LE_0)\). For \(v(1)=0,v(2)=1\), the actual magnetic trace is obtained from
\begin{equation}\label{eq:port}
 v'=np,\quad p'=[2/(s^2n)-k^2n]v,\qquad
 M_k[n]=p(2),\quad Y_k[n]=M_k[n]/(ik).
\end{equation}
Indeed the outer normalized magnetic harmonic is \(Z_0 H_{\rm tan}/E_0=p(2)/(ik)\), using the outer vacuum impedance \(Z_0\) and proper time. A common orientation is fixed. This is a full complex phasor, not an intensity or a local index reading. For a measurable \(n\) the trace is of the continuous flux \(p\), not a separate one-sided derivative times a discontinuous index.

For real band frequencies and \(1\le n\le2\) the exact variational form is
\begin{equation}\label{eq:form}
 M_k[n]=\min_{\substack{v\in H^1[1,2]\\v(1)=0,v(2)=1}}
 \int_1^2 \left(\frac{v'^2+2v^2/s^2}{n}-k^2nv^2\right)ds.
\end{equation}
The derivative coefficient is at least \(1/2\), and the zeroth-order coefficient at least \(103/512>0\). The minimizer is unique, uniformly bounded in \(H^1\) by testing with \(s-1\), and satisfies \eqref{eq:port}. Integration by parts gives the flux identity. This is a stationary wave form, not a frequency-derivative formula for stored energy.

\section{A pointwise calibration forces a quadratic signal}
Write \(\omega_1=\omega_0,\omega_2=5\omega_0/4\), \(\Delta=\omega_2^2-\omega_1^2=9S/16\). In physical units \(n_F=1+\int d\nu_s(\Omega)/(\Omega^2-\omega^2)\), with mass \(\le S\). The independent calibration in this section is \(n_F(s,\omega_1)=n_G(s)\) almost everywhere, not scalar agreement of the first phasor.

\begin{theorem}\label{thm:cal}
Under this additional exact spatial calibration the infimum of the normalized second-frequency mismatch over the material class is
\[
 \inf_F |Y_F(k_2)-Y_G(k_2)|=C_{\rm TE}\lambda^2+O(\lambda^3),
\]
where \(k_2=H\) and
\[
 C_{\rm TE}=\frac{\Delta}{S k_2}\int_1^2
 f^2\{v_0'^2+(2/s^2+k_2^2)v_0^2\}\,ds>0.
\]
Here \(v_0\) is the normalized vacuum solution at \(k_2\).
A legal finite-resonance-at-each-\(\lambda\) medium reaches this leading coefficient.
\end{theorem}
\begin{proof}
At a fixed radius let \(m=\int d\nu_s\le S\), \(x=(\Omega^2-\omega_1^2)^{-1}\), hence \(0<x<1/\Delta\). The calibration gives \(\int x\,d\nu_s=h\); if \(h=0\) positivity forces zero measure. Otherwise \(m>\Delta h\). Weighted Cauchy--Schwarz yields
\[
 \chi_s(\omega_2)-h
 =\Delta\int\frac{x^2}{1-\Delta x}\,d\nu_s
 \ge \frac{\Delta h^2}{m-\Delta h}
 \ge d_*:=\frac{\Delta h^2}{S-\Delta h}.
\]
Equality at positive \(h\) requires mass \(S\) and a single resonance with \(\Omega^2=\omega_1^2+S/h\). Let \(n_*=n_G+d_*\), a bounded legal coefficient at the second frequency. The variational order is strict in the required direction. For \(n_b\ge n_a\), denote their minimizers by \(v_b,v_a\) and set
\[
 D_{ab}[v]=\int_1^2(n_b-n_a)
 \left(\frac{v'^2+2v^2/s^2}{n_an_b}+k_2^2v^2\right)ds.
\]
Testing each form with the other's minimizer gives
\(D_{ab}[v_a]\le M[n_a]-M[n_b]\le D_{ab}[v_b]\).
Thus every eligible medium has mismatch at least
\((M[n_G]-M[n_*])/k_2\). The order cannot be canceled by changes in the field solution.

Subtracting the two weak Euler equations and applying coercivity gives
\(\|v_a-v_b\|_{H^1}\le C\|n_a-n_b\|_\infty\);
testing the forms also gives Lipschitz continuity of \(M\) in the same norm.
Now \(n_*,n_G=1+O(\lambda)\),
\(d_*=(\Delta/S)\lambda^2 f^2+O(\lambda^3)\) uniformly,
and their fields differ from \(v_0\) by \(O(\lambda)\) in \(H^1\).
Cauchy--Schwarz controls the squared-derivative difference in \(L^1\).
The two variational bounds then have the same leading coefficient stated
in the theorem. Positivity follows from \(f>0\) in the open shell and
the nonzero imposed Dirichlet value.

The formal exact optimizer has divergent resonance at \(s=2\).
Instead let \(b_\lambda(s)=\max(h(s),\lambda^2)\), and install a single
oscillator per point with
\[
 \Omega_\lambda^2=\omega_1^2+S/b_\lambda,\qquad
 F_\lambda=S h/b_\lambda .
\]
The mass \(F_\lambda\le S\) vanishes at the outer face, the resonance is
finite at fixed \(\lambda>0\), and both channels use the same oscillator.
At \(\omega_1\) the local match is exact; at \(\omega_2\) its excess is
\(\Delta h b_\lambda/(S-\Delta b_\lambda)\), differing from \(d_*\) by
\(O(\lambda^4)\) uniformly (only where \(h<\lambda^2\)).
The poles are strictly above the band and \(1\le n\le2\) there, since
\(b_\lambda<0.06\). Lipschitz continuity gives the desired upper result.
\end{proof}

Numerical evaluation of the analytic integral at the stipulated \(k_2\)
gives \(C_{\rm TE}\simeq0.70688\). This dimensionless coefficient does not
estimate the cost of obtaining the independent spatial calibration.
A fixed upper resonance cutoff would change the theorem: if
\(\Omega\le\Omega_{\max}\) then
\(\chi(\omega_2)-h\ge h\Delta/(\Omega_{\max}^2-\omega_2^2)\).
The same port order and a single fixed admissible resonance give
order \(\lambda\) rather than \(\lambda^2\), for small \(\lambda\).
The upper construction in Theorem~\ref{thm:cal} uses the absence of that prior.

\section{Every fixed finite uncalibrated menu admits an exact alias}
We remove only the independent spatial calibration; the scalar phasor
at any frequency can still be recorded.

\begin{lemma}\label{lem:weights}
For distinct positive band frequencies \(k_i\) the vacuum flux sensitivities
\[
 K_{k_i}(s)=v_{k_i}'(s)^2+(2/s^2+k_i^2)v_{k_i}(s)^2
\]
are linearly independent on every nonempty open interior interval.
\end{lemma}
\begin{proof}
The variation of \eqref{eq:form} at vacuum in a direction \(\psi\) is
\(-\int\psi K_k\): stationarity removes the variation of the minimizing
field (or use the two minimizing tests and \(H^1\) continuity).

Put \(t=k^2\), \(V=2/s^2\); let \(y''=(V-t)y\), \(y(1)=0,y'(1)=1\).
By coercivity \(y(2;t)\ne0\), and \(v_k=y/y(2;t)\).
For \(W=y'^2+(V+t)y^2\) one has
\(W(1;t)=1,\ W'=4Vyy'+V'y^2\).
Write \(X=s-1\), \(y=\sum c_m(t)X^m\), \(V=\sum V_rX^r\).
Here \(V_r=2(-1)^r(r+1)\), and
\[
 (m+2)(m+1)c_{m+2}=-t c_m+\sum_{r=0}^m V_rc_{m-r}.
\]
Since \(c_0=0,c_1=1\), induction gives
\(\deg c_m\le\lfloor(m-1)/2\rfloor\) and the top monomial of
\(c_{2l+1}\) is \((-1)^lt^l/(2l+1)!\).
In \([X^{2j+1}]W'\), all \(V_r\) with \(r\ge1\) and all \(V'y^2\)
terms have degree at most \(j-1\). The top degree \(j\) in \(yy'\)
requires both indices odd, so equals the coefficient of
\(\sin(2\sqrt{t}X)/(2\sqrt t)\), a formal polynomial series.
Integration in \(X\) yields
\[
 P_j(t)=[X^{2j+2}]W,\qquad
 \deg P_j=j,\quad {\rm lc}(P_j)=\frac{8(-1)^j 2^{2j}}{(2j+2)!}.
\]
In a linear dependence analyticity in \(s\) extends equality to the
Taylor neighborhood. Divide the weights by their nonzero normalization
factors. Constant and \(P_1,\ldots,P_{N-1}\) rows give an invertible
polynomial Vandermonde system at the distinct \(t_i\).
All dependence coefficients therefore vanish.
\end{proof}

\begin{theorem}\label{thm:finite}
For every fixed finite menu of distinct \(k_i\in I_k\), there is a
\(\lambda_*(k_1,\ldots,k_N)>0\) such that for every
\(0<\lambda<\lambda_*\) one legal flat material reproduces the complete
menu of curved phasors exactly. It can use a single common resonance
and strict slack under each local cap.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:weights}, the vector of sensitivities spans
\(\mathbb R^N\) on any compactly contained open interval \(J\).
Select \(N\) distinct centers with invertible evaluation matrix.
Taking nonnegative smooth unit-integral bumps \(\psi_j\) with small
disjoint supports around them gives the invertible integral matrix
\(A_{ij}=\int\psi_jK_{k_i}\). Widths are fixed for the menu, independently
of \(\lambda\).

In physical frequency units choose \(G=S/4\) and let
\[
 \Omega(\lambda)^2=\omega_0^2+G/\lambda,\quad
 q=h+\sum a_j\psi_j,\qquad
 n_F(s,\omega)=1+\frac{q}{1-\lambda(\omega^2-\omega_0^2)/G}.
\]
The response itself extends analytically to a parameter neighborhood of
\((\lambda,a)=(0,0)\), independent of the singular resonance formula
there. For each fixed tag the residual \(R_i=M_{k_i}[n_F]-M_{k_i}[n_G]\)
is real analytic: the matrix of \eqref{eq:port} has bounded analytic
parameter dependence in \(L^\infty\), the ordered-integral series has
terms bounded by \(C^m/m!\), and the terminal first component from
initial data \((v,p)=(0,1)\) is nonzero near vacuum. The normalized
flux is the ratio of terminal components.
At the flat base, \(R=0\) and \(\partial_{a_j}R_i=-A_{ij}\).
Moreover \(\partial_\lambda R_i=0\), since both coefficients have
first variation \(f\) at fixed \(a=0\).
The analytic implicit-function theorem now gives \(R_i=0\) exactly for
one real vector \(a(\lambda)=O(\lambda^2)\), for all sufficiently small
\(\lambda\).

The combined bump support is compact in the open shell, where \(f\)
has a positive minimum. There \(h\) dominates the signed
\(O(\lambda^2)\) correction, and elsewhere \(q=h\ge0\). Hence install
\(F(s)=(G/\lambda)q(s)\ge0\) at the common resonance, with zero outer face.
The global bound \(q\le\lambda+O(\lambda^2)\) gives \(F\le S/2\) for
sufficiently small \(\lambda\). This is one fixed material for the
whole menu, not retuning between probes. Its band denominator is
at least \(1-(9/4)\lambda>1/2\) and \(q=O(\lambda)\) uniformly,
so the whole-band index cap holds. Its resonance is finite at fixed
positive \(\lambda\), above the band, and its response is analytic
near every tag. Exact residual zero is exact full normalized
phasor agreement by \eqref{eq:port}.
\end{proof}

For the constructions in both theorems, passivity is a physical
constitutive property. In vacuum-scaled fields, \(D=E+P\),
\(B_{\rm EM}=H_{\rm field}+\mathcal M\) with local equations
\(\ddot P+\Omega^2 P=F E\) and
\(\ddot{\mathcal M}+\Omega^2\mathcal M=F H_{\rm field}\).
For \(F>0\), add
\((|\dot P|^2+\Omega^2|P|^2+|\dot{\mathcal M}|^2+
\Omega^2|\mathcal M|^2)/(2F)\)
to the positive field energy, omitting uncoupled oscillators at
\(F=0\). Maxwell's equations and these equations give the Poynting
energy balance with the external source; no spatial derivatives of
\(F\) or \(\Omega\) appear. The flux magnitude is at most the energy
density times \(c\), giving finite propagation speed in this ideal
local model. The detuned steady oscillator energy is finite, bounded
in terms of \(F(\Omega^2+\omega^2)/(\Omega^2-\omega^2)^2\), and the
weak TE fields have finite energy. Retarded oscillators with the
same adiabatic preparation select the computed harmonic solution.
For arbitrary allowed kernels at the highest band edge the
adiabatic limit follows by dominated convergence under the finite
band cap and continuous dependence of the flux transfer on its
\(L^1\) coefficients. This does not assert uniform finite-duration
preparation or microscopic availability of the two-channel medium.

\section{An open band cannot be aliased}
\begin{theorem}\label{thm:open}
For every fixed \(0<\lambda\le1/20\), no single comparator
\eqref{eq:stieltjes} reproduces \(Y_G(k)\) on a nonempty open
subinterval of \(I_k\), even without independent spatial calibration.
\end{theorem}
\begin{proof}
\textit{Actual analytic port.}
Let \(\mathcal D=\{\operatorname{Im}k>0\}\cup\{|k|<H\}\).
The integral in \eqref{eq:stieltjes} is holomorphic in \(L^\infty\)
locally on \(\mathcal D\) by the cap and local denominator bounds.
In the disk \(\operatorname{Re}n_F\ge1\); in the upper plane,
\[
 \operatorname{Im}(k n_F)=\operatorname{Im}k
 \left[1+\tfrac12\int
 \left(|\rho-k|^{-2}+|\rho+k|^{-2}\right)d\mu_s\right]>0 .
\]
This follows from the partial fraction decomposition of
\(k/(\rho^2-k^2)\). Thus \(n_F^{-1}\) is locally bounded and
holomorphic too. The curved positive index has the same strict
upper-plane property. Ordered integration of \eqref{eq:port} gives
holomorphic terminal components. There are no normalized-port
poles in \(\mathcal D\): a homogeneous zero-Dirichlet solution would
satisfy
\[
 0=\int_1^2\left(\frac{|v'|^2+2|v|^2/s^2}{n}
                    -k^2n|v|^2\right)ds.
\]
For \(\operatorname{Im}k>0\), divide by \(k\) and take imaginary
parts. Both \(\operatorname{Im}(1/(kn))\) and
\(\operatorname{Im}(-kn)\) are strictly negative, contradicting a
nonzero solution. On real \(|k|<H\) the band cap and monotonicity
below support imply the same coercivity as \eqref{eq:form}, including
\(k=0\); conjugation handles the lower half of the disk. Therefore
\(M=P/U\) is holomorphic throughout \(\mathcal D\).
An exact equality on an open real sub-band, which contains a
portion strictly below \(H\), implies \(M_F=M_G\) throughout
\(\mathcal D\) by the identity theorem. No data on imaginary
frequencies are being assumed.

\textit{Optical depth and uniform material estimate.}
At \(k=i\kappa\), \(\kappa\ge1\),
\(0\le n_F-1\le B/\kappa^2\) a.e.\ uniformly over the material class.
Set \(x(s)=\int_s^2 n(\sigma,i\kappa)d\sigma\), \(T=x(1)\),
\(u(x)=v(s(x))\). The bi-Lipschitz depth map and absolutely
continuous flux imply \(u'=-p\) a.e., with
\[
 -u''+(\kappa^2+Q)u=0,\quad Q(x)=2/[s(x)^2 n(s(x),i\kappa)^2],
 \quad u(0)=1,\ u(T)=0,\quad M=-u'(0).
\]
The trace is valid even for measurable materials. The lengths are in
\([1,2]\), \(0\le Q\le2\). Vacuum has \(T_0=1\),
\(Q_0(x)=2/(2-x)^2\). For the comparator on the common interval,
\(0\le s_F(x)-(2-x)\le B/\kappa^2\) and
\(\|Q_F-Q_0\|_\infty\le8B/\kappa^2\) using derivative bounds
for \(2/(s^2n^2)\) on \(s,n\ge1\).

Write \(m_{Q,T}=-u_{Q,T}'(0)\). Weak maximum comparison gives
\(0\le u_{Q,T}(x)\le e^{-\kappa x}\).
For two potentials on the same interval a Wronskian yields
\[
 m_{Q_b,T}-m_{Q_a,T}=\int_0^T(Q_b-Q_a)u_{Q_b,T}u_{Q_a,T}\,dx.
\]
Consequently potential perturbations change \(m\) by at most
\(\|Q_b-Q_a\|_\infty/(2\kappa)\).
For extension from length one to \(T_F\) with the same potential on
\([0,1]\), a constant Wronskian yields
\(m_1-m_{T_F}=-u_{T_F}(1)u_1'(1)\).
The free Dirichlet solution \(\sinh(\kappa(1-x))/\sinh\kappa\)
dominates \(u_1\); comparing at the zero endpoint gives
\(0\le-u_1'(1)\le\kappa/\sinh\kappa\).
Together the actual flat flux obeys the uniform bound
\begin{equation}\label{eq:flat}
 |M_F(i\kappa)-M_0(i\kappa)|
 \le 4B/\kappa^3+\kappa e^{-\kappa}/\sinh\kappa .
\end{equation}
In particular no smoothness or boundary derivative of the material
was assumed.

\textit{Curved boundary expansion.}
For \(0\le Q\le2\) the same-interval identity with free potential gives
\[
 m_{Q,T}=\kappa\coth(\kappa T)+\int_0^T Q u_{Q,T}u_{0,T}\,dx .
\]
For \(\alpha=\sqrt{\kappa^2+2}\), both \(u\)'s lie between
\(\sinh(\alpha(T-x))/\sinh(\alpha T)\) and \(e^{-\kappa x}\).
It follows that their product differs from \(e^{-2\kappa x}\) by at
most \((2/\kappa)xe^{-2\kappa x}+2e^{-2\kappa T}\),
using \(\alpha-\kappa\le1/\kappa\).
Integrating gives \(m=\kappa+\int_0^T Qe^{-2\kappa x}dx+O(\kappa^{-3})\)
uniformly for \(T\in[1,2]\), \(\kappa\ge1\).
If \(Q\) is smooth with bounded second derivative, Taylor expansion yields
\[
 m=\kappa+\frac{Q(0)}{2\kappa}+\frac{Q'(0)}{4\kappa^2}
     +O(\kappa^{-3}).
\]
The curved and vacuum indices meet those smoothness conditions and
have \(Q(0)=1/2\). Direct differentiation of
\(Q=2/(s^2n^2)\), with \(ds/dx=-1/n\) and \(n_G(2)=1\), gives
\(Q_G'(0)-Q_0'(0)=n_G'(2)\). In the frozen metric,
\begin{equation}\label{eq:curved}
 M_G(i\kappa)-M_0(i\kappa)=
 -\frac{\lambda}{32\kappa^2}
 \left[\frac{3}{1+\lambda/4}+\frac{1}{1-\lambda/4}\right]
 +O(\kappa^{-3}).
\end{equation}
The displayed coefficient is \(n_G'(2)/4<0\) for every fixed
positive \(\lambda\), since differentiation is with respect to
outward radius \(s\). Equations \eqref{eq:flat} and
\eqref{eq:curved} contradict equality at every \(i\kappa\).
\end{proof}

\section{Quantitative separation at fixed curvature}
\label{sec:t122-rev2-quantitative}

The order of quantifiers in the finite-menu alias theorem is important.
Here we fix the curvature first and show that a sufficiently large
predetermined menu distinguishes the curved reference from every allowed
flat material, even with a positive absolute error tolerance. No independent
spatial calibration is used. The result concerns exactly the TE port and
constitutive class of Section~1: $s\in[1,2]$, $\ell=1$,
$0<\lambda\leq 1/20$, $k\in I_k=[3/32,H]$, $H=5/32$,
and a single stationary measurable radial kernel
\[
 n_F(s,z)=1+\int_{(H,\infty)}\frac{d\mu_s(\rho)}{\rho^2-z^2},
 \qquad
 \mu_s\geq0,\qquad \mu_s((H,\infty))\leq B=\frac1{64}.
\]
The real-band index cap $1\leq n_F\leq2$, finite susceptibility at the upper
band edge, vacuum outer face and exterior, and absence of an instantaneous
nonvacuum term are retained. There is no upper resonance cutoff. As before,
the reference index is
\[
 n_G(s)=\frac{(1+\lambda/(2s))^3}{1-\lambda/(2s)}
          \frac{1-\lambda/4}{(1+\lambda/4)^3}.
\]
The error is in the dimensionless normalized complex admittance
$Y_k[n]=M_k[n]/(ik)$, not the local index. All the frequencies below are
dimensionless, and the orientation and time convention are those in
Section~1.

\medskip
\noindent\textbf{Theorem 4 (Quantitative fixed-curvature separation).}
For each fixed $0<\lambda\leq1/20$, put
\begin{align}
 k_-&=\frac3{32},\quad k_0=\frac18,\quad I=[k_-,k_0],
 \quad b_* = \frac9{64},\notag\\
 d&=-n_G'(2)=\frac{\lambda}{8}
   \left(\frac{3}{1+\lambda/4}+\frac{1}{1-\lambda/4}\right),
 \qquad \kappa=\frac{96}{d},\notag\\
 \vartheta&=\frac2\pi
   \left(\arctan\frac{k_0}{\kappa}
                 -\arctan\frac{k_-}{\kappa}\right),
 \qquad
 \eta(\lambda)=\left(\frac{d}{72\kappa^3}\right)^{1/\vartheta},
 \label{eq:t122-rev2-eta}\\
 N_*&=\frac{83}{19},\qquad A_*=2e^{2N_*},\qquad
 \sigma_*=\frac{\eta}{k_0},\notag\\
 m&=\max\left\{10,\left\lceil 2\log_2\frac{4A_*}{\sigma_*}
                        \right\rceil\right\},
 \qquad
 \Delta_\lambda=\frac{\eta}{2(2m+1)k_0^2 e^{2N_*}}.
 \label{eq:t122-rev2-delta}
\end{align}
Here $\vartheta$ denotes a harmonic measure and $\Delta_\lambda$ an
admittance gap; neither is a physical frequency or frequency difference.
All these constants are positive. Then
\begin{equation}
 \inf_F\ \sup_{k\in I}|Y_k[n_G]-Y_k[n_F]|\ \geq\ \eta(\lambda)>0,
 \label{eq:t122-rev2-continuum}
\end{equation}
where the infimum is over the full material class above. Moreover, the
following $m+1$ distinct predetermined frequencies, all strictly below $H$,
suffice:
\begin{equation}
 k_j=\frac7{64}+\frac1{64}\cos\frac{2\pi j}{2m+1},
 \qquad j=0,\ldots,m .
 \label{eq:t122-rev2-menu}
\end{equation}
They satisfy
\begin{equation}
 \inf_F\ \max_{0\leq j\leq m}
     |Y_{k_j}[n_G]-Y_{k_j}[n_F]|\ \geq\ \Delta_\lambda>0.
 \label{eq:t122-rev2-discrete}
\end{equation}
If each measured admittance has absolute complex error at most
$\varepsilon\leq\Delta_\lambda/4$, under either the curved reference or
any allowed material, a separating rule is to accept the reference exactly
when the maximum measured residual from its predicted menu is less than
$\Delta_\lambda/2$.

As $\lambda\downarrow0$, the explicit certificates obey
\begin{equation}
 \log(1/\eta)=\Theta\!\bigl(\lambda^{-1}\log(1/\lambda)\bigr),
 \qquad
 m+1=O\!\bigl(\lambda^{-1}\log(1/\lambda)\bigr),\qquad
 \log(1/\Delta_\lambda)
   =\Theta\!\bigl(\lambda^{-1}\log(1/\lambda)\bigr).
 \label{eq:t122-rev2-scales}
\end{equation}
These are sufficient resource bounds for this construction, not sharp
minimax orders.

\medskip
\noindent\emph{Proof.}
We use the initial-value transfer underlying (2), distinguishing its
unnormalized fields $(v^{\mathrm{iv}},p^{\mathrm{iv}})$ from the
Dirichlet-normalized pair $(v,p)$:
\[
 \begin{pmatrix}v^{\mathrm{iv}}\\ p^{\mathrm{iv}}\end{pmatrix}'
 =
 \begin{pmatrix}
 0&n\\
 2/(s^2 n)-z^2 n&0
 \end{pmatrix}
 \begin{pmatrix}v^{\mathrm{iv}}\\ p^{\mathrm{iv}}\end{pmatrix},
 \qquad
 (v^{\mathrm{iv}},p^{\mathrm{iv}})(1)=(0,1).
\]
Write $U(z)=v^{\mathrm{iv}}(2)$, $P(z)=p^{\mathrm{iv}}(2)$ and
$M(z)=P(z)/U(z)$ wherever $U\ne0$. The pair $(v,p)$ in (2) is
$(v^{\mathrm{iv}},p^{\mathrm{iv}})/U$, so that $v(2)=1$ and $M=p(2)$.
We use $G,F,0$ subscripts on terminal components or on $M$ for the
reference, material and vacuum, respectively. For essentially bounded
$n,1/n$ the transfer is defined by ordered integration in $s$; both
components are absolutely continuous and no radial derivative of $n_F$
is needed.

For real $|k|\leq H$, the index cap extends from $I_k$ down to zero
by positivity and monotonicity in $k^2$ below support, and to negative
frequencies by evenness. Also $1\leq n_G\leq2$ (the index decreases
outwards to $1$ and is bounded above by $(41/40)^3/(39/40)<2$).
Consequently
\[
 \frac{2}{s^2n}-k^2n\geq\frac14-2H^2=\frac{103}{512}>0 .
\]
The ordered transfer preserves nonnegativity, and the differential
equations give $p^{\mathrm{iv}}(s)\geq1$ and
$v^{\mathrm{iv}}(s)\geq s-1$. In particular $U,P\geq1$ over the full
real band including $H$. We do not require holomorphy across $H$,
where resonances can accumulate. The mass cap alone does not imply
the stated real-band index cap at $H$; the latter is a premise of the
class. For the retarded approach $z=H+iy$, $y\downarrow0$,
$|\rho^2-z^2|\geq\rho^2-H^2$ and $\operatorname{Re}n_F\geq1$.
The edge susceptibility thus dominates the integral, and the bounded
radial coefficients converge in $L^1$ by dominated convergence.
Volterra stability gives convergence of the terminal transfer,
consistent with the real edge trace.

\smallskip
\noindent\emph{Imaginary-frequency anchor with explicit remainder.}
At $z=i\kappa$, $\kappa\geq1$, the indices are real and positive, with
$0\leq n_F-1\leq B/\kappa^2$ and $1\leq n_G\leq2$.
Again the positive initial-value transfer gives $U,P\geq1$. For the
normalized solution define the optical depth and its length by
\[
 x(s)=\int_s^2 n(\sigma,i\kappa)\,d\sigma,\qquad
 T=x(1)\in[1,2].
\]
The bi-Lipschitz change of variable gives, for $w(x)=v(s(x))$,
\[
 \begin{gathered}
 w'=-p(s(x)),\qquad -w''+(\kappa^2+Q)w=0,\\
 Q(x)=\frac{2}{s(x)^2n(s(x),i\kappa)^2}\in[0,2],
 \qquad w(0)=1,\qquad w(T)=0.
 \end{gathered}
\]
In particular $M(i\kappa)=-w'(0)$. These identities hold for measurable
radial materials: $w'$ has the continuous flux representative and
$w''=(\kappa^2+Q)w$ holds a.e.

Let $g_r(x)=\sinh(r(T-x))/\sinh(rT)$ and
$\alpha=(\kappa^2+2)^{1/2}$. Weak maximum comparison gives
$0\leq g_\alpha\leq w\leq g_\kappa\leq e^{-\kappa x}$, and comparison
of slopes at their common value $1$ at zero gives
\[
 \kappa\coth(\kappa T)\leq M(i\kappa)
                 \leq \alpha\coth(\alpha T)\leq2\kappa
                 \qquad(\kappa\geq10).
\]
The final inequality uses $\alpha\leq\kappa+1/\kappa$ and
$\coth(\alpha T)\leq\coth(10)<3/2$.

For two potentials $Q_a,Q_b$ on the same interval with the same normalized
Dirichlet values, the Wronskian identity is
\[
 m_b-m_a=\int_0^T(Q_b-Q_a)w_b w_a\,dx,\qquad m_j=-w_j'(0).
\]
It bounds the absolute slope change by
$\|Q_b-Q_a\|_\infty/(2\kappa)$. Vacuum has
$T_0=1$, $Q_0(x)=2/(2-x)^2$. On $[0,1]$,
\[
 0\leq s_F(x)-(2-x)\leq B/\kappa^2,
 \qquad \|Q_F-Q_0\|_\infty\leq8B/\kappa^2,
\]
since each partial derivative of $2/(s^2n^2)$ on $s,n\geq1$ has
modulus at most $4$. For the extension from length one to $T_F$
with the same potential on $[0,1]$, its constant Wronskian gives
$m_1-m_{T_F}=-w_1'(1)w_{T_F}(1)$. The two factors are bounded by
$\kappa/\sinh\kappa$ and $e^{-\kappa}$, respectively. Hence the
uniform flat estimate (4) gives
\begin{equation}
 |M_F(i\kappa)-M_0(i\kappa)|
 \leq\frac{4B}{\kappa^3}+\frac{\kappa e^{-\kappa}}{\sinh\kappa}
 \leq\frac{4B+1}{\kappa^3}
 \qquad(\kappa\geq10).
 \label{eq:t122-rev2-flat}
\end{equation}
Here $\kappa e^{-\kappa}/\sinh\kappa\leq3\kappa e^{-2\kappa}
\leq\kappa^{-3}$ on that range.

For either smooth index (curved or vacuum), comparison with the
zero-potential Dirichlet solution on the same length gives
\[
 M(i\kappa)=\kappa\coth(\kappa T)+
                        \int_0^T Q(x)w(x)g_\kappa(x)\,dx.
\]
Since $g_\alpha(x)\geq e^{-\alpha x}-e^{-\alpha(2T-x)}\geq0$ and
$\alpha-\kappa\leq1/\kappa$, the product estimate
\[
 0\leq e^{-2\kappa x}-w(x)g_\kappa(x)
       \leq \frac{2}{\kappa}x e^{-2\kappa x}
                         +2e^{-2\kappa T}
\]
follows by squaring the lower comparison and bounding
$1-e^{-2(\alpha-\kappa)x}\leq2(\alpha-\kappa)x$.
Its contribution to the slope error is at most
$\kappa^{-3}+8e^{-2\kappa}$.

For an explicit second-derivative bound, put $L_n=\log n_G$,
$a=\lambda/(2s)$, $R(a)=3/(1+a)+1/(1-a)$. Direct differentiation gives
\[
 (L_n)_s=-\frac{\lambda R(a)}{2s^2},\qquad
 (L_n)_{ss}=\frac{\lambda R(a)}{s^3}
                   +\frac{\lambda^2R'(a)}{4s^4}.
\]
On $0\leq a\leq1/40$, $R\leq157/39<5$ and $|R'|<5$; therefore
$|(L_n)_s|\leq1/8$, $|(L_n)_{ss}|\leq1/4$ for the allowed
$\lambda$. Vacuum satisfies the same bounds. For $C_s^*=2/s+2(L_n)_s$
(with $L_n=0$ in vacuum), the chain rule $ds/dx=-1/n$ gives
\[
 Q_x=\frac{Q C_s^*}{n},\qquad
 Q_{xx}=\frac{Q}{n^2}
   \left[(C_s^*)^2-\frac{d C_s^*}{ds}+C_s^*(L_n)_s\right].
\]
Using $|C_s^*|\leq9/4$, $|dC_s^*/ds|\leq5/2$,
$Q\leq2$ and $n\geq1$ yields $|Q_x|\leq9/2$ and
$|Q_{xx}|\leq251/16<20$. Thus Taylor's theorem in the integral against
$e^{-2\kappa x}$ costs at most
$10\int_0^\infty x^2e^{-2\kappa x}\,dx=20/(8\kappa^3)$.
For both indices $Q(0)=1/2$. Extending only its constant and linear
Taylor terms from $T$ to infinity costs at most
\[
 e^{-2\kappa T}
 \left[\frac1{4\kappa}+\frac92
               \left(\frac{T}{2\kappa}+\frac1{4\kappa^2}\right)\right].
\]
Together with $\kappa(\coth(\kappa T)-1)\leq3\kappa e^{-2\kappa}$,
all exponential errors total at most
$(3\kappa+14)e^{-2\kappa}\leq\kappa^{-3}$ for $\kappa\geq10$:
the latter inequality holds at $10$ since $e^{20}>44000$, and
$\kappa^3(3\kappa+14)e^{-2\kappa}$ decreases thereafter.
We obtain, for each smooth index,
\begin{equation}
 \left|M(i\kappa)-\kappa-\frac{Q(0)}{2\kappa}
                      -\frac{Q_x(0)}{4\kappa^2}\right|
 \leq\frac{5}{\kappa^3}.
 \label{eq:t122-rev2-smooth}
\end{equation}
The boundary $s=2$ has $n_G(2)=1$, so
$Q_{G,x}(0)=1/2+n_G'(2)$ and $Q_{0,x}(0)=1/2$.
Differentiating $n_G$ gives exactly $d$ in
\eqref{eq:t122-rev2-eta}, with $\lambda/3\leq d\leq5\lambda/8$.
By \eqref{eq:t122-rev2-flat} and \eqref{eq:t122-rev2-smooth},
\[
 \left|M_G(i\kappa)-M_F(i\kappa)+\frac{d}{4\kappa^2}\right|
 \leq\frac{10+4B+1}{\kappa^3}\leq \frac{12}{\kappa^3}.
\]
In particular, $\kappa=96/d\geq10$ gives the desired signed,
material-uniform anchor
\begin{equation}
 M_F(i\kappa)-M_G(i\kappa)\geq\frac{d}{8\kappa^2}.
 \label{eq:t122-rev2-anchor}
\end{equation}

\smallskip
\noindent\emph{The passive port on the entire upper half-plane.}
The constitutive integral is holomorphic with values in $L^\infty$ in $s$
locally on $\operatorname{Im}z>0$; indeed on compact subsets the two
factors $\rho\pm z$ are uniformly separated from zero, and the mass
bound controls the Cauchy expansions of the integral. Partial fractions
give
\begin{equation}
 \operatorname{Im}(zn_F)=\operatorname{Im}z
 \left[1+\frac12\int_{(H,\infty)}
       \left(\frac1{|\rho-z|^2}+\frac1{|\rho+z|^2}\right)d\mu_s\right]
 \geq\operatorname{Im}z>0 .
 \label{eq:t122-rev2-passivity}
\end{equation}
The same strict sign holds for $zn_G$ since $n_G\geq1$.
In particular $|n|\geq \operatorname{Im}z/|z|$, so $1/n$ is locally
bounded and holomorphic as well. The ordered-integral series for the
transfer has factorial bounds on compact subsets, and $U,P$ are
holomorphic throughout this half-plane.

There are no zeros of $U$ there. If $U=0$, the unnormalized solution
would have both Dirichlet values zero, and multiplying the flux equation
by its conjugate field and integrating by parts would give
\[
 0=\int_1^2
     \left[\frac{|(v^{\mathrm{iv}})'|^2+2|v^{\mathrm{iv}}|^2/s^2}{n}
                      -z^2 n|v^{\mathrm{iv}}|^2\right]ds .
\]
After division by $z$, the imaginary part of the integrand is
strictly negative in integral for any nonzero solution, because
$\operatorname{Im}(1/(zn))<0$ and $\operatorname{Im}(zn)>0$.
The initial flux $1$ precludes the zero solution. This excludes the
hypothetical zero of $U$. Thus $M=P/U$ is holomorphic there.

For the normalized solution the same integration by parts gives
\[
 M(z)=\int_1^2\left[
       \frac{|v'|^2+2|v|^2/s^2}{n}-z^2n|v|^2\right]ds.
\]
It follows that the function $W(z)=-M(z)/z$ is a strict Herglotz
function:
\begin{equation}
 \operatorname{Im}W(z)=\int_1^2\left[
 -\operatorname{Im}\frac1{zn}\left(|v'|^2+\frac{2|v|^2}{s^2}\right)
       +\operatorname{Im}(zn)|v|^2\right]ds>0 .
 \label{eq:t122-rev2-herglotz}
\end{equation}
In particular $Y=iW$ with the orientation and time convention of (2).
The identity concerns the actual normalized TE flux; no assumed
passivity of an unnormalized transfer component is used.

Set
\[
 \mathcal C(z)=\frac{W(z)-i}{W(z)+i}.
\]
Each such Cayley transform is holomorphic, of modulus less than one
throughout the upper half-plane by \eqref{eq:t122-rev2-herglotz}.
At $i\kappa$, $W=iM/\kappa$ and $0<M\leq2\kappa$, so $|W+i|\leq3$.
The exact difference identity and \eqref{eq:t122-rev2-anchor} give
\begin{equation}
 |\mathcal C_G(i\kappa)-\mathcal C_F(i\kappa)|
 =\frac{2|M_G(i\kappa)-M_F(i\kappa)|}
        {\kappa|W_G(i\kappa)+i|\,|W_F(i\kappa)+i|}
 \geq\frac{d}{36\kappa^3}.
 \label{eq:t122-rev2-cayleyanchor}
\end{equation}

\smallskip
\noindent\emph{Two-interval harmonic measure and the real-band gap.}
Let $f_*=(\mathcal C_G-\mathcal C_F)/2$, bounded in modulus by one
on the full upper half-plane. Since $I\cup(-I)$ lies strictly inside
$|z|<H$, the indices and the transfer extend holomorphically to
neighborhoods of its points. The real nonzero denominators established
above imply that $f_*$ is continuous there. On those intervals
$M(k)$ is real and even in $k$; thus $W(k)=-M(k)/k$ is real and odd,
and the formula
\[
 |f_*(k)|=\frac{|W_G(k)-W_F(k)|}
                   {|W_G(k)+i|\,|W_F(k)+i|}
\]
shows that its modulus is even. Write
$q_* =\sup_{I\cup(-I)}|f_*|=\sup_I|f_*|\leq1$.
The harmonic measure of the two intervals at $i\kappa$ is
\[
 \frac1\pi\int_{I\cup(-I)}\frac{\kappa}{x^2+\kappa^2}\,dx
 =\frac2\pi\left(\arctan\frac{k_0}{\kappa}
                      -\arctan\frac{k_-}{\kappa}\right)=\vartheta .
\]
For completeness, map the upper half-plane to the unit disk taking
$i\kappa$ to the center. Apply the submean inequality to
$\max(\log|f_*|,\log t)$, $0<t<1$, on concentric circles and pass
to the boundary by the upper bound zero and reverse Fatou's
inequality. On the two arcs the boundary limsup is at most
$\log\max(q_*,t)$ by continuity, elsewhere at most zero. Endpoints
and the point at infinity have harmonic measure zero. Letting $t$
decrease to zero yields $|f_*(i\kappa)|\leq q_*^{\vartheta}$.
By \eqref{eq:t122-rev2-cayleyanchor}, $q_*>0$ and
$q_*\geq(d/(72\kappa^3))^{1/\vartheta}=\eta$.
For real $k\in I$, $|W_G+i|,|W_F+i|\geq1$ and
$|W_G-W_F|=|Y_k[n_G]-Y_k[n_F]|$. This proves
\eqref{eq:t122-rev2-continuum}. Negative frequencies in the harmonic
measure argument use symmetry, not additional measurements.

\smallskip
\noindent\emph{Transfer collar and finite polynomial norming.}
On $|z|\leq b_*=9/64$, the Stieltjes formula implies
\[
 \operatorname{Re}n_F\geq1,\qquad
 |n_F|\leq 1+\frac{B}{H^2-b_*^2}=\frac{83}{19}=N_*,
 \qquad |1/n_F|\leq1 .
\]
The same bounds hold for the curved index. The induced infinity norm
of the first-order transfer matrix is at most
$\max(N_*,2+b_*^2N_*)=N_*$. The shell has unit radial length, so
$|U|,|P|\leq e^{N_*}$ by the ordered-integral bound. Define
the holomorphic cross product
\[
 D(z)=P_G(z)U_F(z)-P_F(z)U_G(z).
\]
It obeys $|D(z)|\leq A_*=2e^{2N_*}$ on that disk and is holomorphic
in a neighborhood of it (since $b_*<H$). For real $k\in I$, the exact
Cayley difference is
\[
 |\mathcal C_G(k)-\mathcal C_F(k)|
 =\frac{2k|D(k)|}{|-P_G(k)+ikU_G(k)|\,|-P_F(k)+ikU_F(k)|}.
\]
Each denominator factor is at least $P_j(k)\geq1$. Since the left
side has supremum on $I$ at least $2\eta$, we have
$\sup_I|D|\geq\eta/k_0=\sigma_*$. On the same real interval,
using nonvanishing and the \emph{upper} transfer bounds,
\begin{equation}
 |Y_k[n_G]-Y_k[n_F]|
 =\frac{|D(k)|}{k|U_G(k)U_F(k)|}
 \geq \frac{|D(k)|}{k_0 e^{2N_*}}.
 \label{eq:t122-rev2-convert}
\end{equation}
No complex lower bound on $U$ in the collar enters this step.

Let $k_c=7/64$, $r_I=1/64$ so that $I=[k_c-r_I,k_c+r_I]$.
The disk $|z-k_c|\leq2r_I$ lies inside $|z|\leq b_*$.
For the Taylor polynomial $p_m$ of $D$ of degree $m$ at $k_c$,
Cauchy's coefficient bound gives
\[
 \sup_I |D-p_m|\leq A_*\sum_{r=m+1}^{\infty}2^{-r}
                        =A_*2^{-m}=:e_m .
\]
The polynomial need not be evaluated for the menu construction.
Its composition $p_m(k_c+r_I\cos\theta)$ is a trigonometric
polynomial with modes $-m,\ldots,m$. At the $2m+1$ equally spaced
angles $\theta_j=2\pi j/(2m+1)$, $j=0,\ldots,2m$, discrete
Fourier orthogonality recovers each coefficient as the average of
the samples multiplied by unimodular factors. Each coefficient is
therefore bounded in modulus by the maximum sampled modulus.
Summing the $2m+1$ coefficients yields
\[
 \sup_I|p_m|\leq(2m+1)\max_{0\leq j\leq m}|p_m(k_j)|.
\]
Here all $2m+1$ angular samples have been accounted for: their
cosines duplicate exactly in pairs $j,2m+1-j$ except for $j=0$.
The $m+1$ cosines for $0\leq j\leq m$ are distinct and correspond
precisely to \eqref{eq:t122-rev2-menu}. In particular no additional
physical tags are needed. The argument applies to complex polynomials.

It follows that
\[
 \sigma_*\leq\sup_I|D|
 \leq (2m+1)\max_{0\leq j\leq m}|D(k_j)|+(2m+2)e_m .
\]
For $m\geq10$, $2m+2\leq2^{m/2}$ (check $m=10$ and the
increasing ratio thereafter). The choice of $m$ in
\eqref{eq:t122-rev2-delta} gives
$(2m+2)e_m\leq A_*2^{-m/2}\leq\sigma_*/4$.
In particular $\max_j|D(k_j)|\geq\sigma_*/[2(2m+1)]$.
Using \eqref{eq:t122-rev2-convert} proves
\eqref{eq:t122-rev2-discrete} with the stated $\Delta_\lambda$.
All bounds are uniform over the same material class; no attainment
of either infimum is assumed.

\smallskip
\noindent\emph{Error tolerance and scaling.}
For a measured menu $\widehat Y_j$, set
$R_{\mathrm{obs}}=\max_j|\widehat Y_j-Y_{k_j}[n_G]|$.
Under the reference $R_{\mathrm{obs}}\leq\varepsilon\leq
\Delta_\lambda/4$. Under any allowed material, by
\eqref{eq:t122-rev2-discrete} and the triangle inequality,
$R_{\mathrm{obs}}\geq\Delta_\lambda-\varepsilon\geq
3\Delta_\lambda/4$. The threshold $\Delta_\lambda/2$ separates the
two cases.

The stated bounds on $d$ imply $\kappa=\Theta(\lambda^{-1})$.
For $\kappa\geq1$ the harmonic measure satisfies
\[
 \frac{k_0-k_-}{\pi\kappa}\leq\vartheta\leq
                         \frac{2(k_0-k_-)}{\pi\kappa}.
\]
Consequently $\log(1/\eta)=\vartheta^{-1}\log(72\kappa^3/d)$
has the order asserted in \eqref{eq:t122-rev2-scales}.
The formula for $m$ has this same logarithmic growth, and the
additional factor $2(2m+1)k_0^2e^{2N_*}$ in $1/\Delta_\lambda$
changes its logarithm only by $O(\log(m+1))$. This gives the remaining
orders. \hfill$\square$

\medskip
Theorem~2 and Theorem~4 have different quantifier orders. The former
fixes an arbitrary finite menu first and constructs an exact common
material alias for sufficiently small curvature, with a threshold
depending on that menu. The latter fixes any positive allowed
curvature first, then constructs a separating menu and error
tolerance depending on that curvature, before choosing any material.
In particular it does not assert a single uniform finite menu as
$\lambda$ tends to zero. The quantitative constants above are
conservative; the theorem proves sufficient precision and count
bounds for the specified steady-data comparison, not their optimality,
stable recovery of an arbitrary material, or experimental feasibility.


\section{Placement-uniform aliases and deterministic adaptive queries}
\label{sec:uniform}
Theorem~\ref{thm:finite} holds for the whole original band, with a
threshold depending on the individual menu. We now fix the count but
allow its placement to vary, including arbitrary coalescence.
In this section and the next all query tags are in the interior sub-band
$I=[k_-,k_0]=[3/32,1/8]$ of Theorem~4. The full constitutive class
\eqref{eq:stieltjes}, including the original band-edge and index caps,
is unchanged.

\setcounter{theorem}{4}
\begin{theorem}[Uniform fixed-count alias]\label{thm:uniform}
For each fixed integer $m\geq1$ there is $c_m\in(0,1/20]$ such that for
every $0<\lambda<c_m$ and every multiset of at most $m$ tags in $I$,
a single allowed flat material reproduces all their reference phasors
exactly. It may depend on the menu and $\lambda$, but cannot be retuned
between queries. It may be chosen with a smooth nonnegative radial
oscillator-strength profile at one common resonance and pointwise mass
at most $B/2$. A tag repeated $r$ times even permits matching the flux
jet of orders $0,\ldots,r-1$ in the squared frequency there.
The theorem gives no growth-rate estimate for $c_m$ as $m$ increases.
\end{theorem}
\begin{proof}
We work first with exactly $m$ nodes, counted with multiplicity;
a nonempty smaller menu can be padded by repeats. The empty menu
is vacuous. Write $t=k^2$, $V(s)=2/s^2$ and
\[
 \mathcal T_m=\{\tau=(t_1,\ldots,t_m):
        9/1024\leq t_1\leq\cdots\leq t_m\leq 1/64\}.
\]
This is compact even at collisions. For holomorphic $a(t)$ near the
closed disk of radius $R=1/16$, set
\begin{equation}\label{eq:hermite}
 L_i^\tau a=\frac1{2\pi i}\oint_{|\zeta|=R}
              \frac{a(\zeta)}{\prod_{j=1}^i(\zeta-t_j)}\,d\zeta,
 \qquad i=1,\ldots,m .
\end{equation}
These Newton--Hermite divided differences are continuous in $\tau$ and satisfy $|L_i^\tau a|\leq R(3/64)^{-i}\sup_{|\zeta|=R}|a(\zeta)|$.
For $i$ identical nodes $t_*$ this is $a^{(i-1)}(t_*)/(i-1)!$.
Iterating the Cauchy-kernel identity
\[
 \frac1{\zeta-t}=\frac1{\zeta-t_j}
              +\frac{t-t_j}{(\zeta-t_j)(\zeta-t)}
\]
gives, for $|t|<R$,
\begin{equation}\label{eq:newtonrem}
 a(t)=\sum_{i=1}^m(L_i^\tau a)\prod_{j<i}(t-t_j)
                +\prod_{j=1}^m(t-t_j)\,a_*(t),
\end{equation}
where $a_*(t)$ is the contour integral of
$a(\zeta)/[(\zeta-t)\prod_{j=1}^m(\zeta-t_j)]$ divided by $2\pi i$
and is holomorphic in the open disk. Thus simultaneous zero divided
differences imply zero jets to the listed multiplicities.
The rows $L_i^\tau$ are a basis on the dual of the $m$-dimensional jet
space: for Newton polynomials $N_j(t)=\prod_{l<j}(t-t_l)$ one has
$L_i^\tau N_j=\delta_{ij}$. For $i<j$ the integrand has no pole, for
$i=j$ it is $1/(\zeta-t_i)$, and for $i>j$ it decays as $O(\zeta^{-2})$
at infinity. Polynomials of degree less than $m$ evaluate bijectively
into the jets: a polynomial in the kernel is divisible by
$\prod_{j=1}^m(t-t_j)$ and hence is zero. None of these arguments
requires distinct nodes.

\smallskip
\noindent\emph{Actual vacuum sensitivity and confluent rank.}
Use the vacuum IVP $y''=(V-t)y$, $y(1)=0$, $y'(1)=1$, and
$U_0(t)=y(2;t)$. The IVP is entire in $t$, and $U_0$ has no zero
on $|t|\leq1/8$: a homogeneous Dirichlet solution would have
$\int (|y'|^2+(V-t)|y|^2)ds=0$, whose real part is positive
for a nonzero solution since $V\geq1/2$ and $\operatorname{Re}t\leq1/8$.
Thus $u_*=\min_{|t|\leq1/8}|U_0(t)|>0$.

Write $M(t)$ for the normalized flux reparametrized by $t$.
For a perturbation $n=1+\epsilon\psi$ and the normalized vacuum
$(v,p)=(y,y')/U_0$, the first variations satisfy
$\dot v'=\dot p+\psi p$, $\dot p'=(V-t)\dot v-(V+t)\psi v$,
and $\dot v(1)=\dot v(2)=0$. Consequently
$(v\dot p-p\dot v)'=-\psi[p^2+(V+t)v^2]$.
Integrating, with $v(2)=1$, yields the actual flux derivative
\begin{equation}\label{eq:confluentK}
 \dot M=-\int_1^2\psi(s)K(s,t)\,ds,\qquad
 K(s,t)=\frac{y'(s;t)^2+(V(s)+t)y(s;t)^2}{U_0(t)^2}.
\end{equation}
At complex $t$ these are bilinear squares, not moduli. The derivative
is holomorphic near vacuum by the bounded analytic transfer (as
made explicit below). Define real radial functions
$K_i^\tau(s)=L_i^\tau K(s,\cdot)$, which are analytic in $s$
near the radial interval and jointly continuous in $s,\tau$.
Analyticity in $s$ follows from the vacuum ODE away from $s=0$ and
the fixed compact $t$ contour; its denominator bound permits
radial derivative and Taylor-coefficient extraction under the integral.

Revisit the triangular coefficients of Lemma~\ref{lem:weights}.
Writing $X=s-1$, $y=\sum c_l(t)X^l$, $V=\sum V_r X^r$ with
$V_r=2(-1)^r(r+1)$, the exact recurrence is
\[
 (l+1)(l+2)c_{l+2}=-t c_l+\sum_{r=0}^lV_r c_{l-r},
 \qquad c_0=0,\quad c_1=1.
\]
It gives $\deg c_l\leq\lfloor(l-1)/2\rfloor$ and leading term
$(-1)^a t^a/(2a+1)!$ in $c_{2a+1}$. For
$W=y'^2+(V+t)y^2$, $W(1,t)=1$ and $W'=4Vyy'+V'y^2$.
In $[X^{2j+1}]W'$, all $V_r$ terms with $r\geq1$, the
even/even pair at $r=0$, and the $V'y^2$ terms have degree at
most $j-1$. The odd/odd top terms at $r=0$ give
$8\sin(2\sqrt{t}X)/(2\sqrt t)$ as a formal series.
After integration, the polynomials $P_j=[X^{2j+2}]W$
have degree $j$ and leading coefficient
$8(-1)^j2^{2j}/(2j+2)!\ne0$.
Use $1,P_1,\ldots,P_{m-1}$ (not the redundant constant $P_0=4$),
a basis of degree less than $m$.

Suppose $\sum b_iK_i^\tau(s)=0$ on an open radial subinterval.
Analytic continuation to $s=1$ and the preceding coefficient extraction
show that $L=\sum b_i L_i^\tau$ annihilates $1/U_0^2$ and
$P_j/U_0^2$ for $1\leq j<m$. At each root of multiplicity $r$,
multiplication by $U_0^{-2}$ on its jet of orders $0,\ldots,r-1$
is triangular with nonzero diagonal $U_0(t_*)^{-2}$.
It therefore acts invertibly on the full Hermite jet space.
The normalized images of our polynomial basis still span that space.
Consequently $L=0$ on all jets; the dual basis property implies
$b_i=0$. This proves the confluent rank even at complete coalescence,
with the frequency-dependent normalization retained.

\smallskip
\noindent\emph{A common physical resonance and a uniform nonlinear solve.}
Fix a smooth real cutoff $0\leq\chi\leq1$ supported in $[5/4,7/4]$,
positive on its interior. Use radial correction directions
$\psi_j^\tau=\chi K_j^\tau$ and define their Gram matrix
\[
 G_{\tau,ij}=\int_1^2\chi(s)K_i^\tau(s)K_j^\tau(s)\,ds .
\]
The rank just proved makes $G_\tau$ real symmetric positive definite.
Its entries are continuous in the compact menu space, so
\[
 \gamma_m=\min_{\tau\in\mathcal T_m}\lambda_{\min}(G_\tau)>0,
 \qquad
 L_m=\max\left(1,\sup_{\tau,s}
          \bigg(\sum_j|\psi_j^\tau(s)|^2\bigg)^{1/2}\right)<\infty .
\]
In particular $\|G_\tau^{-1}\|_2\leq\gamma_m^{-1}$ and a correction
$\sum a_j\psi_j^\tau$ is bounded in supremum norm by $L_m|a|_2$.

In dimensionless frequency-squared units, take
\begin{equation}\label{eq:commonrho}
 \begin{gathered}
 t_0=k_0^2=B,\quad g=B/4,\quad \rho_\lambda^2=t_0+g/\lambda,\\
 q(s)=h_\lambda(s)+\sum_j a_j\psi_j^\tau(s),\qquad h_\lambda=n_G-1,\\
 n_F(s,t;\tau,\lambda,a)=1+\frac{q(s)}{1-\lambda(t-t_0)/g}.
 \end{gathered}
\end{equation}
When $\lambda>0$ and $q\geq0$ this is exactly the Stieltjes
material with mass $(g/\lambda)q(s)$ at $\rho_\lambda$.
Signed parameter directions and the extension at $\lambda=0$ are
only analytic devices, not allowed physical comparator measures.

For small complex $\lambda,a$ the indices are holomorphic and
uniformly close to vacuum over $|t|\leq1/8$ and all $\tau$:
the dispersion denominator differs from 1 by at most
$36|\lambda|$, and the numerator is bounded using $L_m$ and
$h_\lambda=O(|\lambda|)$. If $\|n-1\|_\infty\leq1/2$,
the transfer matrix of \eqref{eq:port} with $z^2=t$ has infinity
norm at most 5, and its difference from the vacuum matrix is at
most $5\|n-1\|_\infty$. Duhamel's identity on the unit shell with
the common initial vector $(0,1)$ bounds the terminal-vector
difference by $5e^5\|n-1\|_\infty$. Choose a uniform smaller
neighborhood with $\|n-1\|_\infty<u_*/(10e^5)$; there $|U|\geq u_*/2$.
The ordered-integral series and normalized ratios are consequently
analytic on this common collar, with derivatives jointly
continuous in the compact $\tau$ parameter. Applying
\eqref{eq:hermite} to the exact residual $r(t)=M_F(t)-M_G(t)$
gives $\mathcal R_{\tau,i}(\lambda,a)=L_i^\tau r$, a real vector
for real parameters. Uniform differentiation is justified by the
contour bound.

At the common vacuum base $\mathcal R_\tau(0,0)=0$.
The derivative $\partial_\lambda n_G|_0=2/s-1$ is also the derivative
of the family \eqref{eq:commonrho} at $a=0$ (the numerator vanishes
at zero). Hence $\partial_\lambda\mathcal R_\tau(0,0)=0$.
Using \eqref{eq:confluentK} and interchanging the radial integral
and the bounded contour gives
$D_a\mathcal R_\tau(0,0)=-G_\tau$.

Joint continuity and compactness give $\delta_m>0$, within the
common analytic neighborhood and at most $1/20$, such that
\[
 \|D_a\mathcal R_\tau(\lambda,a)+G_\tau\|_2\leq\gamma_m/2
 \quad (|\lambda|\leq\delta_m,\ |a|_2\leq\delta_m)
\]
for all $\tau$. Let
$C_m=\max(1,\tfrac12\sup_{\tau,|\lambda|\leq\delta_m}
|\partial_\lambda^2\mathcal R_\tau(\lambda,0)|_2)$.
Taylor's formula gives $|\mathcal R_\tau(\lambda,0)|_2\leq C_m\lambda^2$.
On the real ball of radius $2C_m\lambda^2/\gamma_m\leq\delta_m$
the update $a\mapsto a+G_\tau^{-1}\mathcal R_\tau(\lambda,a)$
has Lipschitz constant at most $1/2$ and maps the ball into
itself, since its value at zero is bounded by half the radius.
Banach's theorem supplies an exact real solution, uniformly satisfying
\begin{equation}\label{eq:uniformcorrection}
 \mathcal R_\tau(\lambda,a)=0,\qquad |a|_2\leq 2C_m\lambda^2/\gamma_m .
\end{equation}

\smallskip
\noindent\emph{Legalization across the original band.}
The exact $h_\lambda\geq0$ decreases to zero at $s=2$. Choose
$C_h\geq1$ such that $|h_\lambda-\lambda(2/s-1)|\leq C_h\lambda^2$
on the full radial interval for $0\leq\lambda\leq1/20$ (uniform
second derivative of the explicit smooth formula). Let
$\lambda_h=\min(1/20,1/(14C_h))$. On the cutoff support
$2/s-1\geq1/7$, so $h_\lambda\geq\lambda/14$ there for
$\lambda\leq\lambda_h$. Globally, the logarithmic radial derivative
from Section~5 gives $\log n_G(s)\leq(5/2)\lambda\int_1^2 ds/s^2
=5\lambda/4$, so $h_\lambda\leq (5/4)e^{1/16}\lambda<3\lambda/2$.
A sufficient fixed-count threshold is
\begin{equation}\label{eq:cm}
 c_m=\min\left\{\frac1{20},\lambda_h,\delta_m,
 \sqrt{\frac{\delta_m\gamma_m}{2C_m}},
 \frac{\gamma_m}{56L_m C_m}\right\}>0.
\end{equation}
For $0<\lambda<c_m$, the correction has magnitude at most
$\lambda/28$ by \eqref{eq:uniformcorrection}. Thus $q\geq0$
everywhere, $q(2)=0$, and $q\leq2\lambda$. The actual mass is
at most $2g=B/2$, since the factor is $g/\lambda$.
The resonance squared exceeds $H^2$ because
$(H^2-t_0)/g=9/4$ and $\lambda\leq1/20$.
At every real original band frequency the denominator in
\eqref{eq:commonrho} is at least $1-(9/4)\lambda\geq71/80>1/2$,
so $1\leq n_F\leq1+4\lambda\leq6/5<2$ including the edge.
The outer face is vacuum and there is no nonvacuum instantaneous term.
Passivity and finite detuned oscillator energy follow from the same
positive local Lorentz oscillator construction of Section~3.
Here the numerator correction is $O_m(\lambda^2)$ and its
physical mass correction is $O_m(\lambda)$.

By the real transfer positivity of Section~5, the legalized
normalized phasor exists on the whole band. Equation
\eqref{eq:newtonrem} and the exact residual zero in
\eqref{eq:uniformcorrection} give zero jets to the prescribed
multiplicities at the squared tags and in particular equal physical
$Y=M/(ik)$, since $k>0$. Padding proves the result for all smaller
menus. All constants in \eqref{eq:cm} are placement-independent
for the fixed count; no growing-$m$ estimate is used.
\end{proof}

\paragraph{Adaptive consequence.}
Take a deterministic protocol whose exact-reference run stops after
$j\leq m$ queries in $I$, at known $0<\lambda<c_m$.
Simulate that path on the known reference with zero report error;
this fixes the complete list and stop decision in advance.
Theorem~\ref{thm:uniform} gives one material alias for its list.
Its zero-error reports agree on the first query and by induction on
every subsequent query and stop/continue decision. Thus the entire
transcript, including stopping time, is common to both hypotheses.
If $j=0$ the common decision is immediate. A deterministic output
must be wrong in one world; even a randomized terminal decision
on this common transcript has maximum of the two errors at least
$1/2$. Zero report error is admissible at any nonnegative error
radius. The material is fixed before the run, not selected in
response to its tags. This does not assert failure of every finite
protocol at a fixed $\lambda$: its count may grow as $\lambda$ decreases,
as in Theorem~4. It covers the stated fixed hard count, including
curvature-dependent deterministic tag placement and stopping.

\section{A single private random tag and its precision cost}
\label{sec:random}
We now specify an information model. Curvature $\lambda>0$ is fixed
and known; a legal material is chosen \emph{before} the private
random frequency, with knowledge of the protocol but not of its
realization. Let $K$ be exactly continuously uniform on $I$.
One reports $\widehat Y=Y_X(K)+e$, $X=G$ or $F$, where the adversarial
complex report error satisfies $|e|\leq\delta$ under either
hypothesis and may be a measurable function of the realized tag.
The actual tag $K$ is known exactly to the decoder. No stochastic
noise law, retuning of the material, independent spatial calibration,
or quantization of $K$ is assumed. Call rejection of true $G$ the
false positive and acceptance of $G$ under $F$ the false negative;
bound these errors separately in the worst case over allowed
report strategies and, under $F$, over fixed materials.

\begin{theorem}[Random one-tag separation and precision obstruction]
\label{thm:random}
Let $k_c=7/64$, $r_I=1/64$ and use the published constants
$b_*,N_*,A_*,\eta,\sigma_*$ of Theorem~4, equations
\eqref{eq:t122-rev2-eta}--\eqref{eq:t122-rev2-delta}. Define
\begin{equation}\label{eq:betaJ}
 \beta=\frac{\eta}{k_0 A_*}\in(0,1),\qquad
 J=\max\left\{1,\left\lceil
                  \frac{\log(1/\beta)}{\log(10/9)}
                                \right\rceil\right\}.
\end{equation}
Accept $G$ if and only if $|\widehat Y-Y_G(K)|\leq\delta$.
Then the false-positive probability is zero. For $\delta=0$
its worst-case false-negative probability is also zero. For
$0<k_0\delta<\beta^{17}$ it satisfies
\begin{equation}\label{eq:randomerror}
 \Pr_F(\text{false negative})\leq
 \min\{1,12J(k_0\delta/\beta^{17})^{1/J}\}.
\end{equation}
In particular, for $0<\alpha<1$ a sufficient uniform tolerance is
\begin{equation}\label{eq:randomdelta}
 \delta_{\rm suff}(\lambda,\alpha)=
 \frac{\beta^{17}}{k_0}\left(\frac{\alpha}{12J}\right)^J>0 .
\end{equation}

Conversely, fix an integer $m\geq1$ and $0<\lambda<c_m$ from
Theorem~\ref{thm:uniform}. Define the fixed-count constants
\begin{equation}\label{eq:Qm}
 \begin{gathered}
 d_b=(b_*^2+t_0)/g=145/16,\qquad
 E_m=4L_m C_m/\gamma_m+3d_b,\\
 Q_m=2(2+b_*^2)e^{2N_*}E_m .
 \end{gathered}
\end{equation}
For any one uniform-tag decision (even with private decision
randomness) the sum of the two worst-case error probabilities is
at least
\begin{equation}\label{eq:randomlower}
 \min\left\{1,2\left(\frac{\delta k_-}{Q_m\lambda^2}
                                  \right)^{1/m}\right\}.
\end{equation}
Thus if both errors are at most $\alpha<1/2$, necessarily
\begin{equation}\label{eq:randomnecessary}
 \delta\leq\frac{Q_m\lambda^2}{k_-}\alpha^m.
\end{equation}
With zero false-positive error and false-negative target $\alpha$,
replace $\alpha$ in \eqref{eq:randomnecessary} by $\alpha/2$.
These are sufficient and necessary certificates in their
stated regimes, not sharp minimax noise laws.
\end{theorem}
\begin{proof}
\emph{Analytic numerator and uniform witness.}
On the complex disk $|z|\leq b_*=9/64$, the mass cap and positivity
imply $\operatorname{Re}n_F\geq1$, $|n_F|\leq N_*=83/19$ and
$|1/n_F|\leq1$; the reference satisfies the same bounds. Ordered
integration of the actual transfer bounds $|U|,|P|\leq e^{N_*}$.
The numerator
$D=P_G U_F-P_F U_G$ is holomorphic on a neighborhood of the disk
and satisfies $|D|\leq A_*=2e^{2N_*}$.
For real $k\in I$, $U,P\geq1$ and
\begin{equation}\label{eq:randomphysical}
 |Y_G-Y_F|=\frac{|D|}{k|U_GU_F|}.
\end{equation}
Theorem~4 gives more than $\sup_I|Y_G-Y_F|\geq\eta$:
its bounded passive-port Cayley difference has supremum
$\sup_I|\mathcal C_G-\mathcal C_F|\geq2\eta$.
In detail its imaginary anchor at $i\kappa$ is
$|\mathcal C_G-\mathcal C_F|\geq d/(36\kappa^3)$
by \eqref{eq:t122-rev2-cayleyanchor}; the harmonic measure
of $I\cup(-I)$ and symmetry yield the real bound.
On real $I$, the Cayley formula is
\[
 |\mathcal C_G-\mathcal C_F|
 =\frac{2k|D|}{|-P_G+ikU_G|\,|-P_F+ikU_F|}\leq2k|D|,
\]
using $P\geq1$. In particular $\sup_I|D|\geq\eta/k_0=\sigma_*>0$.
This stronger numerator anchor uses the actual Cayley bound,
not only the phasor supremum. The exact-match set on $I$ is a
finite set of zeros of a nonidentically-zero holomorphic numerator
on a neighborhood of a compact interval. At $\delta=0$ it has
uniform-tag probability zero for each fixed material, so the
supremum of those probabilities is zero. This is not probability-one
separation simultaneously for all materials at the same tag.

\smallskip
\noindent\emph{Uniform sublevel control.}
The disk $|z-k_c|\leq2r_I$ is inside $|z|\leq b_*$.
Set $w=(z-k_c)/(2r_I)$ and $F(w)=D(k_c+2r_Iw)/A_*$.
Then $F$ is analytic near the closed unit disk, bounded there by 1,
and $|F(x_*)|\geq\beta$ for some $x_*\in[-1/2,1/2]$.
A uniform physical tag corresponds to uniform real $w$ on this
interval of length one. The material-dependent witness is used
only in the proof. Define the real disk automorphism
\[
 \xi=\frac{w-x_*}{1-x_*w},\qquad
 w=\frac{\xi+x_*}{1+x_*\xi},\qquad
 F_*(\xi)=F\left(\frac{\xi+x_*}{1+x_*\xi}\right).
\]
For the real tag interval, $|\xi|\leq4/5$ (the extrema occur at
opposite endpoints) and the inverse derivative is at most
$(1-(1/2)(4/5))^{-2}=25/9<3$. Also $|F_*|\leq1$ in the unit
disk and $|F_*(0)|\geq\beta>0$.

Jensen's formula on circles with radii tending to 1 bounds the
number $N$ of zeros $a_j$ with $|a_j|\leq9/10$, counted with
multiplicity, by $\log(1/\beta)/\log(10/9)\leq J$.
Indeed for radius $r<1$ avoiding zeros the sum of
$\log(r/|a_j|)$ inside is the circular mean of $\log|F_*|$
minus $\log|F_*(0)|$, at most $\log(1/\beta)$; the limit
also counts zeros exactly on $9/10$.
Divide by the finite Blaschke product
$\prod_{j=1}^N(\xi-a_j)/(1-\overline{a_j}\xi)$.
The removable quotient $G_*$ is analytic and bounded by one on
the unit disk: each finite product tends uniformly to modulus one
on circles approaching its boundary and the maximum principle applies.
It is zero-free on $|\xi|<9/10$, with $|G_*(0)|\geq\beta$.
Harnack's inequality for the nonnegative harmonic
$-\log|G_*|$ in that disk bounds its value on $|\xi|\leq4/5$
by
\[
 \frac{9/10+4/5}{9/10-4/5}\,[-\log|G_*(0)|]
 \leq17\log(1/\beta).
\]
Thus $|G_*|\geq\beta^{17}$ there and each Blaschke factor has
modulus at least $|\xi-a_j|/2$. If $|F_*|\leq\epsilon<\beta^{17}$
then $N\ne0$ and one of the included zeros lies within distance
$2(\epsilon/\beta^{17})^{1/N}\leq2(\epsilon/\beta^{17})^{1/J}$.
Each such disk intersects the real line in length at most
$4(\epsilon/\beta^{17})^{1/J}$. Restrict to the actual tag
image and pull back using the inverse derivative $<3$.
The probability on the original uniform tag interval of length
one in $w$ therefore satisfies
\begin{equation}\label{eq:sublevel}
 \Pr_K(|D(K)|\leq A_*\epsilon)
 \leq\min\{1,12J(\epsilon/\beta^{17})^{1/J}\},
 \qquad 0<\epsilon<\beta^{17}.
\end{equation}
The case $N=0$ has empty sublevel set. All constants are uniform in
the fixed comparator; nonreal zeros and multiplicities have been
included. No polynomial approximation with an uncontrolled sublevel
remainder is involved.

\smallskip
\noindent\emph{Report-error conversion.}
The decision is measurable by continuity of the reference.
Every admissible reference report is accepted, including the
boundary. For a material, acceptance implies
$|Y_G(K)-Y_F(K)|\leq2\delta$ by the triangle inequality,
i.e. overlap of the two closed report disks. By the upper terminal
bound and \eqref{eq:randomphysical}, overlap implies
$|D(K)|\leq2\delta k_0 e^{2N_*}=A_*k_0\delta$.
Using $\epsilon=k_0\delta$ in \eqref{eq:sublevel} proves
\eqref{eq:randomerror}; substitution of \eqref{eq:randomdelta}
gives the error $\leq\alpha$. At any fixed allowed $\lambda$ the
certified radius is positive.
For fixed $\alpha$, Theorem~4 implies
$\log(1/\beta),J=\Theta(\lambda^{-1}\log(1/\lambda))$ and the
logarithm of the inverse sufficient radius in \eqref{eq:randomdelta}
has order $\lambda^{-1}[\log(1/\lambda)]^2$. This is only a
scale of the explicit sufficient certificate.

\smallskip
\noindent\emph{A physically allowed high-order near-coincidence interval.}
For fixed $m$ and $\lambda<c_m$, take the repeated menu consisting
of $m$ copies of the public center $k_c$. Theorem~\ref{thm:uniform}
provides a single legal common-resonance material
\eqref{eq:commonrho} with zero flux residual jet of order
$m-1$ at $t_c=k_c^2$. This is the constructed Hermite property,
not an assumption that repeated samples measure derivatives.
The material is fixed before the private draw and obeys the
original full-band caps proved above.
Since $z^2-t_c=(z-k_c)(z+k_c)$ and $k_c>0$,
multiplication by the terminal denominators gives a zero of
order at least $m$ of $D(z)$ at $k_c$.

In fact the actual numerator correction in \eqref{eq:commonrho}
is bounded by $(2L_m C_m/\gamma_m)\lambda^2$ from
\eqref{eq:uniformcorrection}. On $|z|\leq b_*$,
$|1-\lambda(z^2-t_0)/g|\geq1-\lambda d_b>1/2$,
and the exact index difference is
\[
 n_F-n_G=
 \frac{\sum_j a_j\psi_j^\tau+h_\lambda\lambda(z^2-t_0)/g}
      {1-\lambda(z^2-t_0)/g}.
\]
Using $h_\lambda\leq3\lambda/2$ gives
$\|n_F-n_G\|_\infty\leq E_m\lambda^2$ with \eqref{eq:Qm}.
The two transfer matrices have norm at most $N_*$, and their
difference is bounded by $(2+b_*^2)\|n_F-n_G\|_\infty$
using $|1/n_F|,|1/n_G|\leq1$. Duhamel on the unit shell bounds
the terminal vector difference by $e^{N_*}(2+b_*^2)E_m\lambda^2$.
The bounds for the two propagators multiply to at most $e^{N_*}$
over complementary subintervals. Expanding the cross product and
using the terminal upper bounds gives $|D(z)|\leq Q_m\lambda^2$
on the entire collar, with $Q_m$ of \eqref{eq:Qm}.
No fixed-count correction bound is presumed uniform as $m$ increases.

By Cauchy's Taylor-coefficient estimate on $|z-k_c|\leq2r_I$,
the vanishing jet and the geometric series give
\[
 |D(k)|\leq 2Q_m\lambda^2
                 \left(\frac{|k-k_c|}{2r_I}\right)^m
                 \quad(k\in I).
\]
Now use the \emph{lower} real terminal bound $U_G,U_F\geq1$
in \eqref{eq:randomphysical}:
\[
 |Y_G-Y_F|\leq\frac{2Q_m\lambda^2}{k_-}
                 \left(\frac{|k-k_c|}{2r_I}\right)^m .
\]
For this material the set $S_\delta(F)=
\{k\in I:|Y_G-Y_F|\leq2\delta\}$ therefore contains a centered
interval of half-width
$\min\{r_I,2r_I(\delta k_-/(Q_m\lambda^2))^{1/m}\}$.
Its uniform probability is at least the right-hand side of
\eqref{eq:randomlower}.

On $S_\delta(F)$, report the same midpoint $(Y_G+Y_F)/2$ under
each hypothesis, otherwise the respective noiseless phasor.
These are deterministic measurable post-tag error functions of
modulus at most $\delta$, chosen for the fixed material.
On the common set the conditional erroneous decision probabilities
sum to one, even with private decoder randomness, since the
input $(K,\widehat Y)$ is the same. Integrating, the sum of the
separate worst-case errors is at least $|S_\delta(F)|/|I|$.
This proves \eqref{eq:randomlower}. If both errors are $\leq\alpha$ with $0<\alpha<1/2$,
the saturated branch is impossible and division by 2 followed
by the $m$th power proves \eqref{eq:randomnecessary}.
If false positive is zero the overlap must instead be $\leq\alpha$,
which gives the claimed stronger necessary bound. The theorem
uses the true physical jet comparator with the fixed-count
threshold $c_m$, not a freely chosen analytic response.
\end{proof}

For a useful decision-theoretic summary put
$p_\lambda(\delta)=\sup_F |S_\delta(F)|/|I|$, over prior-fixed legal
materials. The residual rule has zero false-positive error and
worst-case false-negative error exactly $p_\lambda(\delta)$:
midpoint reports attain acceptance on the overlap for each material.
Any uniform-tag decision has maximum of the two worst-case errors
at least $p_\lambda(\delta)/2$ by the same argument. No attainment
of the supremum or exact minimax equality is assumed.
Equations \eqref{eq:randomerror} and \eqref{eq:randomlower}
bound this overlap using the actual constitutive class.
A private continuous draw therefore changes the exact query-count
resource, but at nonzero tolerance precision is a distinct resource.
At $\lambda<c_m$ the physical jet counterexample gives positive
overlap for every $\delta>0$. No optimization in a growing count
$m$, or claim of sharp curvature dependence of necessary precision,
follows from the unestimated constants in \eqref{eq:cm} and
\eqref{eq:Qm}.

\section{Finite private menus and a quantitative support obstruction}
\label{sec:finite-random}

The continuous uniform draw in Section~\ref{sec:random} is a useful
mathematical idealization. Here we remove that randomization idealization
without changing the physical port or the material class. The curvature
is known. Fix a public menu of $K$ distinct, exactly calibrated tags
$k_j\in I=[3/32,1/8]$ and weights $p_j>0$ summing to one. A single
allowed material is chosen knowing this design, but \emph{before} the
private index $j$ is drawn according to $p$. Exactly one physical
admittance is measured. The decoder sees $j$ and $\widehat Y$ with
$|\widehat Y-Y_X(k_j)|\leq\delta$ under either hypothesis $X=G,F$.
The bounded report error can depend on the tag. Terminal decision
randomness is permitted. No continuous random variable, independent
spatial calibration, retuning, or frequency-setting error is assumed.

Let $e_G$ be the worst probability of rejecting the curved reference
under $G$ and $e_F$ the worst probability of accepting it under $F$,
taking suprema separately over admissible report errors and, under $F$,
over prior-fixed legal materials. For fixed $0<\alpha<1/2$, denote by
$K_{\min}(\lambda,\alpha,\delta)$ the minimum support size for
$e_G,e_F\leq\alpha$; use infinity if no such design exists.
$K_{\min}^{0}$ additionally requires $e_G=0$, so
$K_{\min}\leq K_{\min}^{0}$.

\begin{theorem}[Finite private one-tag separation and support bounds]
\label{thm:discrete-random}
Use $\beta,J$ of \eqref{eq:betaJ} and the actual transfer and gap
constants of Theorem~4. The uniform midpoint menu
\begin{equation}\label{eq:midpoint-menu}
 k_j=k_-+(k_0-k_-)\frac{j+1/2}{K},\qquad j=0,\ldots,K-1
\end{equation}
with the decision to accept $G$ precisely when
$|\widehat Y-Y_G(k_j)|\leq\delta$ satisfies
\begin{equation}\label{eq:finite-random-error}
 e_G=0,\qquad e_F\leq
 \min\left\{1,\frac{J}{K}
       +12J\left(\frac{k_0\delta}{\beta^{17}}\right)^{1/J}\right\}
 \quad(0<k_0\delta<\beta^{17}).
\end{equation}
At $\delta=0$ the second term after $J/K$ is zero. In particular,
\begin{equation}\label{eq:finite-random-tol}
 \delta_*=\frac{\beta^{17}}{k_0}
           \left(\frac{\alpha}{24J}\right)^J>0,\qquad
 K_{\min}^{0}\leq\left\lceil\frac{2J}{\alpha}\right\rceil
 \quad (0\leq\delta\leq\delta_*).
\end{equation}

There is a placement-independent, explicitly constructed threshold
$c_m^{\rm eff}>0$ for each integer $m\geq1$, given in
\eqref{eq:eff-threshold} below, and a fixed constant $C_{\rm eff}<\infty$
such that
\begin{equation}\label{eq:eff-rate}
 c_m^{\rm eff}\geq \exp[-C_{\rm eff}m^2\log(m+1)] .
\end{equation}
For $0<\lambda<c_m^{\rm eff}$ every finite support, including arbitrary
positive weights and every decoder, satisfies for every $\delta\geq0$
\begin{equation}\label{eq:weighted-obstruction}
 e_G+e_F\geq \sum_{j=1}^{\min(m,K)}p_{(j)}
           \geq\min(1,m/K),
\end{equation}
where $p_{(1)}\geq\cdots\geq p_{(K)}$ are the sorted weights. Consequently
$K_{\min}\geq\lceil m/(2\alpha)\rceil$ and
$K_{\min}^{0}\geq\lceil m/\alpha\rceil$ in that regime.

As $\lambda\downarrow0$ at fixed $\alpha$, and for
$0\leq\delta\leq\delta_*(\lambda,\alpha)$, these estimates give
\begin{equation}\label{eq:finite-bracket}
 \begin{aligned}
 \Omega\left(\frac{1}{\alpha}
       \sqrt{\frac{\log(1/\lambda)}{\log\log(1/\lambda)}}\right)
 &\leq K_{\min}(\lambda,\alpha,\delta)
 \leq K_{\min}^{0}(\lambda,\alpha,\delta)\\
 &\leq O\left(\frac{\log(1/\lambda)}{\alpha\lambda}\right).
 \end{aligned}
\end{equation}
The necessary support bound applies even to exact reports. These orders
are not matching. For exact fair-bit sampling a sufficient worst-case
bit count is $O(\log(1/\lambda))$ at fixed confidence, while any sampler
with a hard fair-bit bound needs $\Omega(\log\log(1/\lambda))$ bits.
The number of physical measurements in the sufficient construction
remains exactly one.
\end{theorem}

\subsection{The finite-grid upper bound}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:discrete-random}]
Theorem~4 and its proof give, for the holomorphic physical cross
product $D=P_G U_F-P_F U_G$,
\[
 |D(z)|\leq A_*=2e^{2N_*}\quad (|z|\leq b_*),\qquad
 \sup_{I}|D|\geq\eta/k_0,
 \quad U_X,P_X\geq1\ \text{on } I .
\]
Here $b_*=9/64$ and $N_*=83/19$; the last witness uses the actual
bounded Cayley difference $\sup_I|\mathcal C_G-\mathcal C_F|\geq2\eta$,
not an assumed complex lower bound on $U$. Since $b_*<H$ the numerator
is analytic in a neighborhood of the closed disk. With $k_c=7/64$,
$r_I=1/64$, form $f(w)=D(k_c+2r_Iw)/A_*$. It is bounded by one in the
unit disk, and there is an $x_*\in[-1/2,1/2]$ with $|f(x_*)|\geq\beta$.

For completeness recover the interval \emph{cover} underlying
\eqref{eq:sublevel}, which is stronger than a bound on the continuous
sublevel measure alone. Set $\xi=(w-x_*)/(1-x_*w)$ and
$f_*(\xi)=f((\xi+x_*)/(1+x_*\xi))$. The real tag interval maps inside
$|\xi|\leq4/5$, with inverse real derivative at most $25/9<3$.
The transformed function is bounded by one and $|f_*(0)|\geq\beta$.
Jensen's formula on radii approaching one counts at most
$J$ zeros $a_i$ in $|\xi|\leq9/10$, with multiplicity:
their sum of logarithmic radial contributions is bounded by
$\log(1/\beta)$, and each contributes at least $\log(10/9)$
in the limit. Dividing by the finite Blaschke product of those $N\leq J$
zeros gives a removable quotient $g_*$ bounded by one (maximum
modulus on circles approaching the boundary), zero-free on
$|\xi|<9/10$ and with $|g_*(0)|\geq\beta$.
Harnack applied to $-\log|g_*|$ gives $|g_*|\geq\beta^{17}$ on
$|\xi|\leq4/5$. Each Blaschke factor has modulus at least
$|\xi-a_i|/2$ there. Hence for $0<\epsilon<\beta^{17}$,
$|f_*|\leq\epsilon$ implies that some distance to a zero is at most
$2(\epsilon/\beta^{17})^{1/N}\leq
2(\epsilon/\beta^{17})^{1/J}$. If $N=0$ the sublevel is empty.
Intersect the zero disks with the real image of the tag interval,
then pull back using the derivative bound. The result is a cover
of the $w$ sublevel by at most $J$ closed real intervals of
individual length at most $12(\epsilon/\beta^{17})^{1/J}$.
At zero threshold there are at most $J$ distinct real zero points.
Endpoints, nonreal zeros, and multiplicities cause no exception.

The tags \eqref{eq:midpoint-menu} are exactly
$w_j=-1/2+(j+1/2)/K$, at spacing $1/K$. A closed interval of length
$\ell$ contains at most $\lfloor K\ell\rfloor+1$ atoms, since the
distance between extreme atoms is at least the number of intervening
spacings divided by $K$. Summing over the cover counts at most
$J+12KJ(\epsilon/\beta^{17})^{1/J}$ atoms, with overlaps safely
overcounted. At $\epsilon=0$ the count is at most $J$.

The physical decision accepts every admissible reference report,
including the boundary of its error disk. Under $F$ acceptance
requires $|Y_G-Y_F|\leq2\delta$, and \eqref{eq:randomphysical} and
the upper terminal bounds give $|D(k_j)|\leq
2\delta k_0e^{2N_*}=A_*k_0\delta$. Thus put $\epsilon=k_0\delta$
in the count and divide by $K$. This proves
\eqref{eq:finite-random-error}. The additive $J/K$ is essential;
a continuous measure bound alone would not justify finite sampling.
In \eqref{eq:finite-random-tol} each term in the bound is at most
$\alpha/2$. In the exact-oracle case $K\geq\lceil J/\alpha\rceil$
already suffices. The certified scale follows from
\eqref{eq:t122-rev2-scales}: $J=\Theta(\lambda^{-1}\log(1/\lambda))$,
and at fixed $\alpha$,
$\log(1/\delta_*)=\Theta(\lambda^{-1}[\log(1/\lambda)]^2)$.
This is a sufficient precision scale, not a necessary noise law.
\end{proof}

\subsection{A quantitative confluent Gram bound}

We now quantify the actual placement-uniform construction of
Theorem~\ref{thm:uniform}. The constants here are deliberately
conservative. The proof uses its physical normalized sensitivity,
not an independently fitted spectral polynomial.

\begin{lemma}[Uniform inverse estimate for the true sensitivity Gram matrix]
\label{lem:gramquant}
Choose the fixed smooth cutoff $\chi(s)=
\exp[-1/((s-5/4)(7/4-s))]$ on $5/4<s<7/4$ and zero elsewhere.
For the directions of Section~\ref{sec:uniform}, i.e.\
$K_i^\tau=L_i^\tau K$ with $K$ in \eqref{eq:confluentK},
$\psi_i^\tau=\chi K_i^\tau$ and
$G_{\tau,ij}=\int_1^2\chi K_i^\tau K_j^\tau\,ds$, there are explicit
positive numbers $\underline\gamma_m$ and $M_m\geq1$ such that,
uniformly over $\tau\in\mathcal T_m$,
\begin{equation}\label{eq:quantgram}
 \lambda_{\min}(G_\tau)\geq\underline\gamma_m
       \geq e^{-C m^2\log(m+1)},\qquad
 \sup_s\|(\psi_j^\tau(s))_{j=1}^m\|_2\leq M_m,\quad
 \log M_m=O(m).
\end{equation}
The constant $C$ depends only on the fixed collars and cutoff.
\end{lemma}
\begin{proof}
\emph{Uniform analytic bounds.}
Use $t=k^2$, $X=s-1$, $V=2/s^2$, and the vacuum IVP
$y''=(V-t)y,\ y(1)=0,\ y'(1)=1$, $U_0=y(2,t)$.
For $|t|\leq1/8$ the real-shell vacuum matrix has norm less than
$3$, so $|y|,|y'|\leq e^3$, $|y''|\leq3e^3$.
On $1\leq s\leq1+1/(6e^3)$ one has $|y'|\geq1/2$.
The real part of its complex energy identity gives
\[
 \operatorname{Re}\big[y'(2)\overline{U_0}\big]
 =\int_1^2(|y'|^2+(V-\operatorname{Re}t)|y|^2)\,ds
 \geq\frac{1}{24e^3}.
\]
Since the left side is at most $e^3|U_0|$, we have
\begin{equation}\label{eq:quant-u0}
 u_0=e^{-6}/24\leq |U_0(t)|\leq e^3\quad (|t|\leq1/8).
\end{equation}
On the radial disk $|X|\leq7/8$ and $|t|\leq R=1/16$, the straight
complex radial path stays away from $s=0$, $|V|\leq128$, and the
vacuum matrix norm is less than $129$. Its analytic solution has
$|y|,|y'|\leq e^{129}$ there, hence
$|W|\leq W_0=130e^{258}$ for
$W=y'^2+(V+t)y^2$. These holomorphic bounds hold on the stated compact
sets with analytic neighborhoods. In particular they are for
bilinear squares at complex $t$, as required by the true flux
derivative \eqref{eq:confluentK}.

For $s_t=3/64$ the Hermite contour \eqref{eq:hermite} has bound
$|L_i^\tau a|\leq R s_t^{-i}\sup_{|t|=R}|a|$ regardless of
collisions. Let $b\in\mathbb R^m$ have norm one and
$F_b(s)=\sum_i b_i K_i^\tau(s)$.
Equation \eqref{eq:quant-u0}, the radial bound and the contour give
\begin{equation}\label{eq:quant-Mm}
 M_m=\max\{1,\sqrt m\,R s_t^{-m}W_0/u_0^2\},\qquad
 \sup_{|X|\leq7/8}|F_b(1+X)|\leq M_m .
\end{equation}
The direction norm on the real shell has the same bound: the cutoff
is supported at $X\leq3/4$ and vanishes outside its support.
Each $K_i^\tau$ is real for real $s$.
On $E=[5/16,3/8]$ in $X$, the product
$(s-5/4)(7/4-s)\geq3/128$, so $\chi\geq\chi_0=e^{-128/3}$.

\smallskip
\noindent\emph{Coefficient determinant and normalization.}
Use the exact triangular polynomials of Section~\ref{sec:uniform},
$P_j(t)=[X^{2j+2}]W$ with degree $j$ and leading coefficient
$8(-1)^j4^j/(2j+2)!$. They follow from the actual vacuum
recurrence and $W'=4Vyy'+V'y^2$ derived there. Use the basis
$(1,P_1,\ldots,P_{m-1})$ (rather than including the redundant
constant $P_0=4$). Its monomial coefficient matrix $T$ is triangular.
With empty product one at $m=1$, define
\begin{align}
 d_m&=\prod_{j=1}^{m-1}\frac{8\cdot4^j}{(2j+2)!},
 &H_m&=\max\{1,mW_0(8/7)^{2m}R^{-m}\}. \notag\\[-2pt]
 |\det T|&=d_m,\qquad \|T\|_2\leq H_m,
 &\|T^{-1}\|_2&\leq H_m^{m-1}/d_m. \label{eq:quant-det}
\end{align}
The matrix norm bound follows by radial Cauchy at $7/8$ and then
$t$ Cauchy at $R$ for the polynomial coefficients; the inverse
bound follows from the product of singular values.
Using $(2j+2)!\leq(2m)^{2m}$ gives
$\log(1/d_m)\leq2m^2\log(2m)$, and $\log H_m=O(m)$.
There is no inverse Vandermonde in inter-node spacings.

To account for $U_0(t)^{-2}$, take the Newton polynomials
$N_i(t)=\prod_{l<i}(t-t_l)$ and let $Q_i$ be the Hermite interpolant of
$U_0^2N_i$, explicitly
$Q_i=\sum_{j=1}^m L_j^\tau(U_0^2N_i)N_j$.
The exact remainder in \eqref{eq:newtonrem} shows
$Q_i/U_0^2-N_i$ vanishes to the prescribed multiplicities
since \eqref{eq:quant-u0} excludes zeros of $U_0$.
Consequently $L_j^\tau(Q_i/U_0^2)=\delta_{ji}$, even at complete
coalescence. This step is needed for the normalized physical
directions. On $|t|=R$, $|U_0^2N_i|\leq e^6(5/64)^{i-1}\leq e^6$;
the monomial coefficient one-norm of $N_j$ is at most
$(1+1/64)^{j-1}$. The monomial coefficient two-norm of $Q_i$
is thus bounded above by
\[
 B_m^{\rm pol}=m^{3/2}R s_t^{-m}e^6(1+1/64)^m .
\]
Its coordinate norm in the polynomial basis of
\eqref{eq:quant-det} is at most $B_m^{\rm pol}H_m^{m-1}/d_m$.

Write $C_0=F_b(1)$ and
$C_j=[X^{2j+2}]F_b(1+X)$ for $1\leq j<m$.
These are the functional $\sum_l b_l L_l^\tau$ applied to the
basis divided by $U_0^2$, by the separated contour and radial
analyticity. Some $|b_i|\geq1/\sqrt m$, and
$b_i=\sum_l b_l L_l^\tau(Q_i/U_0^2)$.
Cauchy--Schwarz in the basis thus yields
\[
 \max_j |C_j|\geq a_m=\frac{d_m}{m B_m^{\rm pol}H_m^{m-1}}.
\]
On the circle $|X|=r_s=1/16$ the Cauchy coefficient inequality
gives the positive radial witness
\begin{equation}\label{eq:quant-rad-anchor}
 \sup_{|X|=r_s}|F_b(1+X)|\geq A_m^{\rm rad}
     =\min(M_m,a_m r_s^{2m}) .
\end{equation}
The order $2m$ upper bounds all the chosen coefficient orders,
including the constant. All constants here are independent of $\tau$
and $b$. In particular
$\log(1/A_m^{\rm rad})\leq O(m^2\log(m+1))$.

\smallskip
\noindent\emph{Analytic propagation to the actual cutoff.}
Put $f(X)=F_b(1+X)$ and $S=\sup_E|f|$. Interpolate $f$ at
$n+1$ equally spaced radial points $x_j$ of $E$, of step $1/(16n)$,
$n\geq1$. On $|X|\leq1/16$, $|X-x_j|\leq7/16$ and
$\prod_{l\ne j}|x_j-x_l|=(1/(16n))^n j!(n-j)!$.
Thus the sum of the cardinal polynomial moduli is bounded by
$(7n)^n2^n/n!\leq(14e)^n$.
The analytic interpolation remainder is the contour integral
\[
 \frac{1}{2\pi i}\oint_{|\zeta|=7/8}
 \frac{f(\zeta)}{\zeta-X}
     \prod_{j=0}^{n}\frac{X-x_j}{\zeta-x_j}\,d\zeta .
\]
This follows by the residues at $X$ and the interpolation nodes.
Each ratio on the contour is at most $(7/16)/(1/2)=7/8$, and
the prefactor is at most $(7/8)/(13/16)=14/13<2$.
Hence $\sup_{|X|\leq1/16}|f(X)|\leq
(14e)^n S+2M_m(7/8)^{n+1}$.
Take
\[
 n_m=\max\left(1,\left\lceil
       \frac{\log(4M_m/A_m^{\rm rad})}{\log(8/7)}\right\rceil\right),
 \qquad S_m=\frac{A_m^{\rm rad}}{2(14e)^{n_m}} .
\]
Together with \eqref{eq:quant-rad-anchor}, this gives $S\geq S_m$.
Here $n_m=O(m^2\log(m+1))$; the propagation costs an exponential in
$n_m$, not an exponential in its square.

On $E$ the radius-$1/4$ Cauchy estimate yields $|f'|\leq4M_m$.
At a point of maximum modulus $S$ on $E$, at least one side has
length $1/32$ or more. On that side a segment of length
$\min(1/32,S/(8M_m))\geq S/(32M_m)$ has $|f|\geq S/2$,
since $S\leq M_m$. Therefore $\int_E|f|^2\,dX\geq S^3/(128M_m)$.
For each real unit vector $b$,
$b^TG_\tau b=\int_1^2\chi |F_b|^2\,ds$ is bounded below by
\begin{equation}\label{eq:gamma-explicit}
 \underline\gamma_m=\frac{\chi_0 S_m^3}{128M_m}>0 .
\end{equation}
All placements, including repeated nodes, were covered. The matrix
is real symmetric, so the unit-vector lower bound is precisely a
minimum eigenvalue lower bound. The logarithms of its reciprocal
factors are $O(m^2\log(m+1))$, proving \eqref{eq:quantgram}.
\end{proof}

\subsection{Quantitative nonlinear radius and legal aliases}

\begin{proof}[Proof of \eqref{eq:eff-rate} and the common-alias threshold]
A Gram lower bound alone does not quantify a nonlinear solution.
Use exactly the one-resonance family \eqref{eq:commonrho}, now
with the cutoff of Lemma~\ref{lem:gramquant}:
\[
 \begin{gathered}
 t_0=B,\quad g=B/4,\quad \rho_\lambda^2=t_0+g/\lambda,\\
 h_\lambda=n_G-1,\quad q=h_\lambda+\sum_i a_i\psi_i^\tau,\qquad
 n_F=1+\frac{q}{1-\lambda(t-t_0)/g}.
 \end{gathered}
\]
For real $\lambda>0$ and $q\geq0$ its physical mass is $(g/\lambda)q$
at $\rho_\lambda$. Complex or signed intermediate parameters
are analytic devices only.

For complex $|\lambda|\leq1/8$ the reference formula gives
\[
 |n_G|\leq\frac{(17/16)^3}{15/16}
            \frac{33/32}{(31/32)^3}<2 .
\]
Hence $|h_\lambda|\leq3$, with $h_0=0$ and
$\partial_\lambda h_0=2/s-1$. The $\lambda$-Taylor coefficients
are bounded by $3\cdot8^j$; summing proves
$|h_\lambda|\leq48|\lambda|$ for $|\lambda|\leq1/16$ and, for real
$0\leq\lambda\leq1/20$,
$|h_\lambda-\lambda(2/s-1)|\leq C_h\lambda^2$, $C_h=384$.
Let
\[
 \epsilon_0=\min(1/2,u_0/(10e^5)),\qquad
 r_m=\min\left(\frac1{144},
       \frac{\epsilon_0}{4(48+\sqrt m M_m)}\right).
\]
On the complex polydisc $|\lambda|\leq r_m$, $|a_i|\leq r_m$
the denominator differs from one by at most $36|\lambda|$
for $|t|\leq1/8$ and has modulus at least $3/4$.
The numerator norm is at most $(48+\sqrt m M_m)r_m$.
Both indices are thus within $\epsilon_0$ of vacuum on the
entire collar. If $\|n-1\|_\infty\leq1/2$, the transfer matrix
norm is at most $5$ and its difference from vacuum is at most
$5\|n-1\|_\infty$ (using the reciprocal difference and $|t|\leq1/8$).
Duhamel with complementary subinterval bounds gives terminal-vector
difference at most $5e^5\|n-1\|_\infty$, so
$|U|\geq u_0/2$, $|M|\leq2e^5/u_0$. This proves a common holomorphic
neighborhood for the exact normalized response. No complex physical
measure was required.

The exact residual $\mathcal R_{\tau,i}=L_i^\tau(M_F-M_G)$
is analytic in this polydisc, and each component is bounded by
$Z_m=4e^5R s_t^{-m}/u_0$. On the concentric half polydisc,
Cauchy's estimates bound every second partial by
$T_m=8Z_m/r_m^2$ (the factor $2!$ for a pure second derivative
is included). The actual derivatives at the origin are those
proved in Section~\ref{sec:uniform}:
$\mathcal R_\tau(0,0)=0$, $\partial_\lambda\mathcal R_\tau(0,0)=0$,
and $D_a\mathcal R_\tau(0,0)=-G_\tau$.
In particular the first derivative in curvature cancels, and the
normalization and the minus sign in \eqref{eq:confluentK} are
retained. On real line segments in the half polydisc,
\[
 \|D_a\mathcal R_\tau(\lambda,a)-D_a\mathcal R_\tau(0,0)\|_2
 \leq m T_m(|\lambda|+\sqrt m\,\|a\|_2).
\]
The factor $m$ comes from converting a maximum-entry matrix
bound to the spectral norm; $\sqrt m$ comes from summing the
coordinate changes. Set
\[
 \delta_m^{\rm par}=\min\left(\frac{r_m}{2},\frac1{20},
     \frac{\underline\gamma_m}{2mT_m(1+\sqrt m)}\right),\qquad
 C_m^{\rm up}=\max(1,\sqrt m\,T_m/2).
\]
For $|\lambda|,\|a\|_2\leq\delta_m^{\rm par}$ the derivative
perturbation is at most $\underline\gamma_m/2$;
Taylor gives $\|\mathcal R_\tau(\lambda,0)\|_2
\leq C_m^{\rm up}\lambda^2$. The real map
$a\mapsto a+G_\tau^{-1}\mathcal R_\tau(\lambda,a)$ contracts
with constant at most $1/2$ on the ball of radius
$2C_m^{\rm up}\lambda^2/\underline\gamma_m\leq\delta_m^{\rm par}$.
Its value at zero has norm at most half that radius; hence it
maps the ball into itself. Banach contraction gives an exact
real zero $\mathcal R_\tau(\lambda,a)=0$ in the ball.

To ensure physical legality choose the explicit threshold
\begin{equation}\label{eq:eff-threshold}
 c_m^{\rm eff}=\min\left\{
  \frac1{20},\frac1{14C_h},\delta_m^{\rm par},
  \sqrt{\frac{\delta_m^{\rm par}\underline\gamma_m}{2C_m^{\rm up}}},
  \frac{\underline\gamma_m}{56M_m C_m^{\rm up}}
                  \right\}.
\end{equation}
For $0<\lambda<c_m^{\rm eff}$ the correction norm is at most
$\lambda/28$, and $h_\lambda\geq\lambda/14$ on its support
since $2/s-1\geq1/7$ there. The exact $h_\lambda$ is nonnegative,
vanishes at the outer face and globally $h_\lambda\leq3\lambda/2$,
as proved in Section~\ref{sec:uniform}. Thus $0\leq q\leq2\lambda$,
$q(2)=0$, and the actual oscillator mass is at most $2g=B/2$.
The resonance $\rho_\lambda>H$ since $(H^2-t_0)/g=9/4$.
On the full original operating band the denominator is at least
$71/80>1/2$, so $1\leq n_F\leq1+4\lambda\leq6/5<2$,
including the edge $H$. All original constitutive caps, finite edge
susceptibility, vacuum outer face and absence of instantaneous
nonvacuum response are satisfied by this positive detuned oscillator.
By the exact Hermite remainder and real terminal positivity,
the residual zero means equality of the physical admittances at
all the prescribed tags. Fewer than $m$ tags may be padded with
repeats; no measured derivatives are assumed.

From the explicit formulas,
$\log M_m,\log(1/r_m),\log Z_m,\log T_m,\log C_m^{\rm up}=O(m)$.
By Lemma~\ref{lem:gramquant}, $\log(1/\underline\gamma_m)
\leq O(m^2\log(m+1))$. The reciprocal logarithms of all entries
of $\delta_m^{\rm par}$ and \eqref{eq:eff-threshold} are thus
bounded above by $O(m^2\log(m+1))$. Taking a minimum of positive
entries takes the maximum of these logarithms. This establishes
\eqref{eq:eff-rate} with a fixed $C_{\rm eff}$ for all $m\geq1$.
The threshold is sufficient for a true placement-uniform nonlinear
alias, not an estimate of the largest possible threshold.
\end{proof}

\subsection{Weighted support lower bound, noise and random bits}

\begin{proof}[Proof of the converse and resource bracket]
Fix an arbitrary public menu and weights. For
$\lambda<c_m^{\rm eff}$ select the common exact alias for the
$\min(m,K)$ largest-weight tags before the draw.
Under both hypotheses zero report error is admissible for any
$\delta\geq0$; on these tags the input to the decoder is identical,
so its conditional error probabilities sum to one, even with
terminal decision randomness. Integrate with the common weights:
the two worst errors sum to at least the selected mass, itself
at least $\min(1,m/K)$ by averaging the largest weights.
This proves \eqref{eq:weighted-obstruction}. If both errors are
at most $\alpha<1/2$, $K\leq m$ is impossible; then
$K\geq\lceil m/(2\alpha)\rceil$.
With $e_G=0$ the bound is $K\geq\lceil m/\alpha\rceil$.

For clarity, for any fixed design the residual test has $e_G=0$
and worst $e_F$ equal to the supremal weighted mass of its tags
with $|Y_G-Y_F|\leq2\delta$ over prior-fixed materials.
Indeed those report disks intersect exactly on this condition;
a common midpoint realizes acceptance there. The same midpoint
under both hypotheses gives the lower bound by that overlap
mass on the sum of worst errors for any decision. Elsewhere
choose noiseless respective reports. This argument does not
replace probability by interval length for nonuniform menus
or require attainment of a supremum over the material class.

Let $L=\log(1/\lambda)$ and, for sufficiently large $L$,
$m=\lfloor a\sqrt{L/\log L}\rfloor$, with a fixed $a>0$ satisfying
$C_{\rm eff}a^2\leq1/2$. Then $\log(m+1)\leq\log L$ and
$C_{\rm eff}m^2\log(m+1)\leq L/2$, so
$\lambda=e^{-L}<e^{-L/2}\leq c_m^{\rm eff}$ strictly.
The integer support lower bound therefore gives the first order
in \eqref{eq:finite-bracket}, with its log-log denominator.
The upper was proved using \eqref{eq:finite-random-tol}.
This establishes the bracket; it gives no sharp support exponent.

To implement the sufficient uniform grid with finite fair bits,
take $K=2^{\lceil\log_2(2J/\alpha)\rceil}$, between $2J/\alpha$
and $4J/\alpha$ (strict at the upper endpoint). Exactly
$\log_2 K$ private independent fair bits choose the index.
This is $O(\log(1/\lambda))$ at fixed confidence.
Any sampler with a hard bound of $b$ fair bits has support
$K\leq2^b$ (pad unused bits if it stops early). Hence
$b\geq\log_2(m/(2\alpha))$, or in this regime
\[
 b\geq \tfrac12\log_2 L-\tfrac12\log_2\log L
              +\log_2(1/\alpha)-O(1).
\]
At fixed confidence this is $\Omega(\log\log(1/\lambda))$.
For arbitrary nonuniform weights the same top-$m$ constraint
also gives entropy at least
$(1-2\alpha)\log_2(m/(2\alpha))$: the mass past the top $m$
is at least $1-2\alpha$, and each of those weights is at most
$2\alpha/m$. This does not equate entropy and worst-case bit cost.
No additional measured tags are required by the fair-bit
implementation. Theorem~\ref{thm:discrete-random} is proved.
\end{proof}

Precision is a separate resource. The same legal family with $a=0$
and $q=h_\lambda$ obeys all caps for every allowed $\lambda$.
On $|z|\leq b_*$ put $d_b=(b_*^2+t_0)/g=145/16$.
Its exact index mismatch is bounded by $3d_b\lambda^2$, using
$h_\lambda\leq3\lambda/2$ and the dispersion denominator of
modulus greater than $1/2$. The common transfer bounds and Duhamel,
as in the proof of \eqref{eq:Qm}, yield
$|D|\leq Q_{\rm base}\lambda^2$ where
$Q_{\rm base}=2(2+b_*^2)e^{2N_*}\cdot3d_b$.
Using the \emph{lower} real terminal bound $U_X\geq1$ gives
$|Y_G-Y_F|\leq Q_{\rm base}\lambda^2/k_-$ on all of $I$.
Thus if $\delta\geq Q_{\rm base}\lambda^2/(2k_-)$ the same
midpoint reports can be used at every tag and the sum of errors
is at least one, irrespective of support. This is a coarse
impossibility condition, not a sharp precision threshold.
The ideal continuous repeated-jet precision obstruction in
Theorem~\ref{thm:random} is deliberately retained as an idealization;
its interval probabilities are not automatically valid for
arbitrary discrete weights.

Measuring an entire menu deterministically would consume many
physical calls, unlike drawing one index. The adaptive replay of
Section~\ref{sec:uniform} now admits the explicit threshold
\eqref{eq:eff-threshold}: simulate the exact reference path of
length at most $m$, then select one legal comparator for that
list before the run. The same stopping decision is replayed.
This does not forbid a curvature-dependent deterministic count
outside that small-curvature regime. The support and fair-bit
orders are nonmatching. The determinant estimate in
\eqref{eq:quant-det} loses the product of all triangular leading
coefficients, and radial propagation adds a further large
constant; the actual normalized Gram minimum may behave differently.
No matching minimax noise, support or random-bit law is claimed.
Exact calibrated frequency settings and the prior-fixed material
remain assumptions even in the finite implementation.

\section{What the distinction does and does not identify}
All results concern the same physical TE scalar port, metric,
operating band and oscillator budget. The mathematical Pleba\'nski
medium $n_F=n_G$ would reproduce all frequencies, but its instantaneous
nonvacuum response is excluded by \eqref{eq:stieltjes}.
Pointwise calibration imposes an ordered dispersion contrast, whereas
finitely many scalar constraints allow positive spatial oscillator
directions to cancel the flux residual. The continuum identity forces
a high-imaginary-frequency coefficient beyond the capacity of the
bounded oscillator mass. Private randomization adds a distinct
information resource at known curvature, now with a finite
implementation.

\renewcommand{\labelitemi}{$\bullet$}
\begin{itemize}
\item Theorem~\ref{thm:cal}: independent spatial calibration and a
second frequency force the sharp positive
$C_{\rm TE}\lambda^2+O(\lambda^3)$ mismatch.
\item Theorem~\ref{thm:finite}: every fixed finite predetermined menu
on the original band has an exact alias at sufficiently weak curvature;
the original threshold may depend on the menu.
\item Theorem~\ref{thm:open}: no exact alias on a nonempty open sub-band
at any fixed allowed positive curvature.
\item Theorem~4: at fixed curvature, a curvature-dependent finite
predetermined menu separates uniformly with explicit positive absolute
noise tolerance. At $\lambda=1/20$ the certificate gives
$1.84\times10^7$ tags and $\log_{10}(\Delta_\lambda/4)\simeq-2.76\times10^6$;
these are illustrative sufficient bounds, not necessary resources.
\item Theorem~\ref{thm:uniform}: on $I$, every fixed hard count $m$
has a positive placement-independent threshold, including arbitrarily
clustered or repeated tags. Deterministic adaptive replay including
stopping fails in this regime even without report error.
\item Theorem~\ref{thm:random}: a private uniform continuous tag suffices
almost surely with exact reports and uniformly at positive explicit
tolerance \eqref{eq:randomdelta}. The physical confluent-jet comparator
forces the necessary precision \eqref{eq:randomnecessary}
at $0<\lambda<c_m$. This result retains its idealized continuous
probability law.
\item Theorem~\ref{thm:discrete-random}: the finite midpoint grid needs
only one physical readout at the positive tolerance
\eqref{eq:finite-random-tol}, with no continuous private seed.
The quantified Gram estimate \eqref{eq:quantgram} and threshold
\eqref{eq:eff-threshold} give the nonmatching support bracket
\eqref{eq:finite-bracket}, and the necessary lower bound persists
with exact reports and arbitrary weights. Sufficient private fair
bits grow as $O(\log(1/\lambda))$ at fixed confidence; the necessary
hard-bit bound is $\Omega(\log\log(1/\lambda))$.
\end{itemize}

The quantifiers matter: fixing the deterministic count before making
curvature small is different from fixing curvature before choosing
a sufficiently large menu. Section~\ref{sec:finite-random} quantifies
a sufficient weak-curvature threshold for growing counts rather than
assuming uniformity from compactness. A randomized experiment still
requires a prior-fixed material and exactly calibrated possible
tags. It does not permit retuning after the draw. Support size,
private randomness, physical measurement count and report precision
are separate resources. The continuous theorem is not used as a
finite-support probability law; the finite proof counts bad
intervals including the additional atom-count term.
Analytic continuation makes the sufficient precision and inverse
estimates very conservative. The support, bit and precision bounds
are not matching laws, nor do they establish a sharp minimax rate.
The open-band result is exact-data discrimination of the reference
against the specified class, not stable reconstruction of arbitrary
materials.

Unknown calibration, real material spectral cutoffs, absorption,
anisotropy, other polarizations, boundary conditions, spacetime
dynamics and finite-time clock data are not covered. We do not
infer curvature uniquely among all physical mechanisms. Experimental
resource estimates would require measured oscillator budgets and
readout calibration with actual precision, as well as material
feasibility. The accompanying coefficient and constant checks
supplement, but do not replace, the analytic proofs.

\section*{AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.


\begin{thebibliography}{9}
\bibitem{plebanski} J. Pleba\'nski, Electromagnetic waves in gravitational
fields, Phys. Rev. \textbf{118}, 1396 (1960).
\href{https://doi.org/10.1103/PhysRev.118.1396}{DOI}.
\bibitem{shim} H. Shim, F. Monticone and O. D. Miller,
Fundamental limits to the refractive index of transparent optical
materials, \href{https://arxiv.org/abs/2103.15697}{arXiv:2103.15697}.
\bibitem{welters} A. Welters, Y. Avniel and S. G. Johnson,
Speed-of-light limitations in passive linear media,
Phys. Rev. A \textbf{90}, 023847 (2014).
\href{https://doi.org/10.1103/PhysRevA.90.023847}{DOI}.
\end{thebibliography}
\end{document}